\documentclass[a4paper,10pt]{amsart}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[latin1]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{booktabs}
\usepackage{array}

\newtheorem{thm}[equation]{Theorem}

\newtheorem*{thm*}{Theorem}

\newtheorem{lem}[equation]{Lemma}
\newtheorem{prop}[equation]{Proposition}

\theoremstyle{definition}
\newtheorem{ex}[equation]{Example}
\newtheorem{rem}[equation]{Remark}

\newtheorem{defn-lem}[equation]{Definition-Lemma}

\newtheorem*{rem*}{Remark}

\numberwithin{equation}{section}

\usepackage[hidelinks]{hyperref}

\newcommand{\triv}{{\textbf{1}}}
\def\R{\mathbb R}

\def\Z{\mathbb Z}
\def\A{\mathbb A}
\def\Q{\mathbb Q}
\def\C{\mathbb C}
\def\cF{\mathcal F}

\def\ira{\stackrel{\sim}{\longrightarrow}}
\def\hra{\hookrightarrow}
\def\ra{\rightarrow}

\def\g{\mathfrak g}
\def\O{\mathcal O}
\def\p{\mathfrak p}
\def\ww{\mathsf w}
\def\vv{\mathsf v}

\def\<{\langle}
\def\>{\rangle}
\def\Hom{{\rm Hom}}

\def\GL{{\rm GL}}

\def\Tcat{\mathsf T}
\def\Aut{\mathsf{Aut}_{\rm adm}}
\def\cA{\mathcal A}
\def\cZ{\mathcal Z}
\def\J{\mathcal J}
\def\cM{\mathcal M}
\def\cD{\mathcal D}
\def\cX{\mathcal X}
\def\Qb{\overline{\Q}}
\def\xx{\mathbf x}
\def\rk{\operatorname{rk}}
\def\im{\operatorname{im}}
\def\soft{\operatorname{soft}}
\def\res{\operatorname{res}}
\def\E{\mathbb E}
\newcommand{\gen}[1]{\<#1\>_{\rm aut}}

\begin{document}

\title[ATG as automorphic forms]{Arithmetic Tensor Geometry as / and Automorphic Forms }
\author{Harald Grobner}
\dedicatory{Notes compiled using AI}
\thanks{These notes are the outgrowth of prompts -- which may be more romantically called ``discussion'' -- which the author inserted into ChatGPT 6.3 Astra. Several formulations in the body of the text are taken from the material supplied by the chat, and, most importantly, the results presented here were derived for the most part by the machine. The latter includes the proof of the Simultaneous Adelic Comparison Theorem, \cite{Sim}, Thm.\ 1.3, using the claimed results of Alp\"oge+ / Rodgers. The author's role was to ask the right questions and to give the right ``automorphic hints'', like, the mulitiplicity statement of \S 3.2, which is the basis of the main result.}
\address{Harald Grobner, Faculty of Mathematics, University of Vienna, Oskar-Morgenstern-Platz 1, A-1090 Vienna, Austria}
\email{harald.grobner@univie.ac.at}

\keywords{Arithmetic Tensor Geometry, ATG, Automorphic representations, Eisenstein series, integral tensors, adelic comparison, GRH, BSD}
\subjclass[2010]{11F70, 22E55; 11F99, 11G99}
\date{\today}

\begin{abstract}
Let $F$ be an arbitrary number field and let $n\geq 3$. We construct a faithful functor $\Psi$ from the category of integral tensors $\Tcat_I(R)$ with a given number of factors $I=\{1,\ldots,k\}$ to the category of admissible automorphic representations of $\GL_n(\A_F)$. We recover from the automorphic representation $\Psi(T)$ the rational and the integral orbit of the tensor $T$ as well as its reduction orbits modulo prime ideal powers. Using a claimed arithmetic estimate of Rodgers, we deduce the simultaneous adelic comparison on the resulting isomorphism classes, which is a/the major ingredient in the applications of Arithmetic Tensor Geometry to the Extended Riemann hypothesis and to the rank conjecture of Birch and Swinnerton-Dyer.
\end{abstract}

\maketitle

\vskip 10pt

\section*{Introduction}

\noindent Let $F$ be an algebraic number field with ring of integers $R=\O_F$. Given, for instance, two matrices with entries in $R$, we may ask whether one can be obtained from the other by invertible row and column operations over $F$, over $R$, or over the various residue class rings $R/\p_\vv^b$. Already the matrices
$$I_2\qquad\textrm{and}\qquad {\rm diag}(1,p^m),\qquad m\geq 1,$$
over $\Z$ illustrate the difference between the first two questions, which seem to be a starting point of what has very recently become fashionable under the name ``Arithmetic Tensor Geometry''. In this note we are interested in whether all three questions can be answered (naturally) by means of automorphic representation theory, morally bypassing ATG in its major applications to ERH and BSD. Admitting the work of Alp\"oge-Anonymous and Claude, the non-surprising answer shall be ``yes''.

\medskip
\noindent More precisely, let $I=\{1,\ldots,k\}$, $k\geq 1$, and denote by $\Tcat_I(R)$ the category whose objects are tensors $T\in\bigotimes_{i\in I}L_i$ on given finite free $R$-modules $L_i$. A morphism $f:T\ra U$ is a family of $R$-linear maps $f_i:L_i\ra L'_i$ such that $(\bigotimes_i f_i)T=U$. We write $T_F$ for the tensor obtained by extension of scalars to $F$ and $T\cong_R U$ (resp.\ $T\cong_F U$) if the two tensors are equivalent over $R$ (resp.\ over $F$).

\medskip
\noindent We follow the notation of \cite{grobner-book}, Sect.\ 9.2. Let $\A$ and $\A_f$ denote the rings of adeles and finite adeles of $F$, respectively. For $G=\GL_n$ over $F$ put
$$G_\vv=G(F_\vv),\qquad G_\infty=\prod_{\vv\mid\infty}G_\vv,\qquad
G(\A)=G_\infty\times G(\A_f).$$
Write $\g_\infty$ for the Lie algebra of $G_\infty$ and $\cZ(\g_\infty)$ for the center of its complex universal enveloping algebra. We take the standard maximal compact subgroup
$$K_\A=K_\infty\times K_{\A_f},\qquad
 K_\infty=\prod_{\vv\mid\infty}K_\vv,\qquad
 K_{\A_f}=\prod_{\vv\nmid\infty}K_\vv,$$
where $K_\vv=\GL_n(\O_\vv)$ at a finite place and $K_\vv$ is the orthogonal or unitary group at a real or complex place, respectively.

\medskip
\noindent By an admissible automorphic representation we mean an admissible $(\g_\infty,K_\infty,G(\A_f))$-module isomorphic to a subquotient of the space $\cA(G)$ of complex-valued $K_\infty$-finite automorphic forms, cf.\ \cite{grobner-book}, Def.\ 11.21 and Lem.\ 11.22. We denote the $\rho$-isotypic component of a module $V$ by $V(\rho)$, specifying the compact group when necessary. By \cite{grobner-book}, Def.\ 10.41 and Lem.\ 10.42, admissibility amounts to
$$\dim_\C V^{K_f}(\rho_\infty)<\infty$$
for every open compact subgroup $K_f$ of $G(\A_f)$ and every irreducible representation $\rho_\infty$ of $K_\infty$. We allow representations of infinite length and denote the resulting category, with all intertwining operators as morphisms, by $\Aut(G)$.

\medskip
\noindent In \cite{grobner-book}, Def.\ 12.6, the subquotient is taken in $\cA_{\J}(G)$ for a fixed ideal $\J\subseteq\cZ(\g_\infty)$ of finite codimension. Here $\cA_{\J}(G)$ consists of the forms annihilated by some power of $\J$, the power being allowed to depend on the form. Although we allow the full space $\cA(G)$ in the definition of $\Aut(G)$, a single maximal ideal $\J$ suffices for all $\Psi(T)$, cf.\ Sect.\ \ref{sect:multiplicity}.

\begin{thm*}
For each $n\geq 3$ there is a faithful functor
$$\Psi=\Psi_{F,I}:\Tcat_I(R)\longrightarrow\Aut(G),$$
which reflects isomorphisms and for which
$$\Psi(T)\cong\Psi(U)\qquad\textrm{if and only if}\qquad T\cong_R U.$$
All the representations $\Psi(T)$ have trivial central character and the same generalized infinitesimal character. Moreover, the following assertions hold.
\begin{enumerate}
\item There are two elements $X,Y\in\cZ(\g_\infty)$ and a character $\kappa$ of $K_\A$, independent of $T$, such that the action of $X,Y$ on $\Psi(T)^{K_\A}$ (resp.\ on the $\kappa$-isotypic subspace $\Psi(T)(\kappa)$) determines the $F$-orbit (resp.\ the $R$-orbit) of $T$ and hence, for $T\neq 0$, the minimum height $h_F$ (resp.\ $h_R$) of Sect.\ \ref{sect:height}. Furthermore, $\gen{\Psi(T)^{K_\A}}\cong\cF(T_F)$, functorially in $T$, where $\gen{\cdot}$ denotes the submodule generated by the indicated vectors and $\cF$ is the faithful functor of Sect.\ \ref{sect:central}.
\item For every rational prime $p$, the dimensions of the spaces of invariant vectors at the principal congruence levels at $p$ determine the orbits of all reductions of $T$ modulo $\p_\vv^b$, $\vv\mid p$. For a given format and a given $\p_\vv^b$, every complex-valued function on these orbits is a linear combination of the normalized differences in \eqref{eq:levels}. For a morphism $f$ the ranks of the corresponding maps determine the elementary divisors of each $f_i$ at $\vv$.
\item Assuming the arithmetic input of Sect.\ \ref{sect:input}, there is a geometric tensor functional $H$ and, for each rational prime $p$, a probability measure as in Thm.\ \ref{thm:sim}, such that, writing $M=[\Psi_{F,I}(T)]$,
$$0\leq\sum_{\vv\nmid\infty}\beta_\vv\big(H(M;\xx)-\E_{\mu_{F,\vv}}P_\lambda(M;\xx)\big)\leq\lambda h_R(M).$$
The choices are simultaneous in $F\subset\Qb$, $I$, the non-zero integral tensor $T$, the positions $\xx$ and $\lambda>0$. For the products of shared labels considered in Sect.\ \ref{sect:labels}, the upper bound may be replaced by $\lambda(h_R-h_F)$, even for the individual local functionals.
\end{enumerate}
\end{thm*}

\medskip
\noindent The applications of arithmetic tensor geometry in \cite{ERH} and \cite{BSD} use adelic comparison. For this purpose it suffices to work with isomorphism classes of automorphic representations, with the factors and their positions specified. The following table summarizes the distinction established in Sects.\ \ref{sect:obstructions} and \ref{sect:applications}.

\begin{center}
\small
\begin{tabular}{@{}p{.46\textwidth}p{.49\textwidth}@{}}
\toprule
{\it Obstructions for the full image of $\Psi$} & {\it Data used in adelic comparison}\\
\midrule
Fullness and invariant recognition of morphisms & Existence of restrictions at congruence levels\\
Strong monoidality of $\Psi$ & Products and direct sums on indexed classes\\
Descent of individual archimedean values & The minimum height $h_R$ of the integral orbit\\
\bottomrule
\end{tabular}
\end{center}

\noindent More precisely, once $H$ has been fixed, the existence of the simultaneous comparison measures is equivalent to the family of inequalities \eqref{eq:criterion}. We prove these inequalities using \cite{R}, Thm.\ 4.6. This is the point at which the arithmetic input enters our argument.

\section{Integral tensors and their orbits}\label{sect:orbits}

\subsection{The construction of the functor}\label{sect:construction}
For each $F$ we fix an embedding $\sigma:F\hra\C$ and write $V^\sigma=V\otimes_{F,\sigma}\C$ for an $F$-vector space $V$. The functor $\Psi$ is given by
\begin{equation}\label{eq:functor}
\Psi(T):=M_F(T_F)\oplus\big(M_R(T)\otimes(\omega\circ\det)\big)
          \oplus\bigoplus_\alpha\Pi_\alpha\otimes_\C W_\alpha(T).
\end{equation}
The first two summands account for the $F$- and the $R$-orbit of $T$, respectively. The character $\omega$ distinguishes them. The third summand accounts for the reductions of $T$ and of the morphisms $f$ modulo prime ideal powers. All auxiliary choices involved in the definition of $\Psi$ are made independently of $T$.

\subsection{The supports of a tensor}\label{sect:supports}
Let $V_i=L_i\otimes_R F$, $d_i=\dim_F V_i$ and put
$$S_i=S_i(T):=\im\left(\bigotimes_{j\neq i}V_j^\vee\stackrel{T_F}{\longrightarrow}V_i\right),\qquad
  r_i:=\dim_F S_i,\qquad D_i:=L_i\cap S_i,$$
where the arrow denotes contraction with $T_F$. Choosing bases adapted to the $S_i$, one sees that $T_F\in\bigotimes_i S_i$ and that $S_i$ is contained in every subspace of $V_i$ supporting $T_F$ in the $i$-th factor. Since $L_i/D_i$ is torsion-free, it is projective over $R$. Splitting off the $D_i$ in the $L_i$ and extending scalars to $F$ shows that already $T\in\bigotimes_i D_i$.

\medskip
\noindent If $f:T\ra U$ is a morphism, contraction yields $S_i(U)\subseteq f_i(S_i(T))$. Hence, if the tuples of ranks agree, $f_i$ induces an isomorphism $S_i(T)\ira S_i(U)$ and an injection $D_i(T)\hra D_i(U)$ of finite index. It follows that for $B=F,R$ a composition of two morphisms induces a $B$-isomorphism on the supports if and only if both morphisms do. Indeed, the ranks cannot increase and, at constant ranks, the indices multiply.

\subsection{Two finite sets of representatives}\label{sect:arrays}
We shall associate with $T$ two finite sets $\cM_F$ and $\cM_R$ of integral coefficient arrays, the coefficients being ordered lexicographically.
\begin{enumerate}
\item For $B=F$ consider all bases of the $S_i$ for which the coefficients of $T_F$ are integral. Such bases exist, as we may clear denominators by rescaling one of the bases.
\item For $B=R$ consider all $R$-bases of the modules $D_i^+:=D_i\oplus(\det_R D_i)^\vee$, viewing $T$ as a tensor on the $D_i^+$ by means of the first summands. These modules are free by the Steinitz classification, cf.\ \cite{milne}, Thm.\ 20.15.
\end{enumerate}
In either case we retain precisely those arrays $A=(a_j)_{j=1}^N$ for which
$$\sum_{j=1}^N\sum_{\tau:F\hra\C}|\tau(a_j)|^2$$
is minimal. The discreteness of the image of $R$ under the Minkowski embedding shows that the resulting sets are finite and non-empty. For the zero tensor we take the empty array, i.e., $N=0$.

\medskip
\noindent An isomorphism on the supports preserves $\cM_B$. In the integral case we extend it to the $D_i^+$ by the inverse dual of its determinant on the second summand. Conversely, a common array for two tensors of the same ranks identifies their rational supports and, for $B=R$, also their integral supports, by intersection with the standard lattices. It remains to identify the complements. Over $F$ this only requires their dimensions. Over $R$ their ranks and their Steinitz classes $[\det_R D_i]^{-1}$ determine them up to isomorphism. Consequently, the data $(r_i,d_i)_{i\in I}$ and $\cM_B$ determine the entire $B$-orbit of $T$.

\subsection{Two heights}\label{sect:height}
For a place $\vv$ of $F$ above a place $\ww$ of $\Q$, let $|\cdot|_\vv$ be the normalized absolute value of \cite{grobner-book}, Sect.\ 9.1, pp.~113--114. In the definition of heights we use the extension $\nu_\vv$ of the usual absolute value on $\Q_\ww$. More precisely, we put
$$n_\vv=[F_\vv:\Q_\ww],\qquad
\beta_\vv=\frac{n_\vv}{[F:\Q]},\qquad
\nu_\vv(a)=|a|_\vv^{1/n_\vv}\quad(a\in F_\vv).$$
Thus $\nu_\vv(z)$ is the usual modulus at a complex place, whereas $|z|_\vv=z\bar z$. For an idele $a=(a_\vv)_\vv\in\A^\times$ we obtain
$$\frac{1}{[F:\Q]}\log |a|_\A
=\frac{1}{[F:\Q]}\sum_\vv\log|a_\vv|_\vv
=\sum_\vv\beta_\vv\log\nu_\vv(a_\vv).$$
At a finite place let $\O_\vv$ be the ring of integers of $F_\vv$ and $\p_\vv$ the corresponding prime ideal of $R$. For a tensor $T$ with coefficients $a_j$ write
$$\nu_\vv(T)=\begin{cases}
(\sum_j\nu_\vv(a_j)^2)^{1/2}&\textrm{if }\vv\mid\infty,\\
\max_j\nu_\vv(a_j)&\textrm{if }\vv\nmid\infty.
\end{cases}$$
For $T\neq 0$ put
$$h_\infty(T):=\sum_{\vv\mid\infty}\beta_\vv\log\nu_\vv(T),\qquad
  h_B(T):=\min_{\substack{U\in\bigotimes_i R^{d_i}\\ U\cong_B T}}h_\infty(U),\qquad B=F,R.$$
Here and below we use bases of the $L_i$ whenever we speak of the coefficients of $T$. To see that the minima exist, observe first that $h_\infty(U)\geq 0$ by the product formula applied to any non-zero coefficient of $U$. Multiplying one factor by a unit preserves the orbit and the height. By Dirichlet's unit theorem we may therefore assume that the differences $\log\nu_\vv(U)-h_\infty(U)$, $\vv\mid\infty$, are bounded in absolute value by a constant depending only on $F$. The assertion follows again by discreteness.

\section{Eisenstein series and the action of the center}\label{sect:central}

\subsection{Two elements of the center}\label{sect:taylor}
Let $B_0$ denote the upper triangular Borel subgroup of $G$. We consider the normalized induction from $B_0(\A)$ of the characters $|\cdot|_\A^{\mu_i}$, $1\leq i\leq n$, where $\sum_i\mu_i=0$. Here $|\cdot|_\A$ is the idelic norm of Sect.\ \ref{sect:height}. With the normalization of \cite{grobner-book}, Def.\ 4.29 and Sect.\ 15.2.1, a section $f_\mu$ satisfies
$$f_\mu(bg)=\prod_{i=1}^n|b_{ii}|_\A^{\mu_i+(n+1-2i)/2}\, f_\mu(g),\qquad b\in B_0(\A).$$
Let $E(\mu)$ be the Eisenstein series attached to the spherical section, which is identically one on $K_\A$, and fix a real point $\mu^0$ sufficiently far inside the chamber of absolute convergence with $\mu_i^0-\mu_{i+1}^0>1$. As consecutive entries of $\rho_{B_0}$ differ by one, the condition $\mu^0-\rho_{B_0}>0$ of \cite{grobner-book}, Prop.\ 15.16, is satisfied. In particular, $E(\mu^0)$ takes a strictly positive value at the identity.

\medskip
\noindent By the Harish-Chandra isomorphism at the archimedean place determined by $\sigma$ we may choose two elements $X,Y\in\cZ(\g_\infty)$, acting on $E(\mu)$ by
$$s=p_2(\mu)-p_2(\mu^0),\qquad t=p_3(\mu)-p_3(\mu^0),\qquad p_j(\mu)=\sum_{i=1}^n\mu_i^j,$$
respectively. At a complex place we use one of the two factors of the complexified Lie algebra, observing that the differential of $(z\bar z)^\mu$ is $(\mu,\mu)$. Varying the first three parameters only and keeping their sum fixed, we obtain local coordinates $s,t$ at $\mu^0$, as is immediate from the Vandermonde determinant for $p_1,p_2,p_3$. Hence, writing
$$E(\mu)=\sum_{a,b\geq 0}E_{a,b}s^at^b,$$
we obtain
$$XE_{a,b}=E_{a-1,b}\qquad\textrm{and}\qquad YE_{a,b}=E_{a,b-1},$$
with the convention that a coefficient having a negative index is zero. Both operators commute with the entire module action, since $K_\infty$ acts by inner automorphisms on this factor. Applying $X^aY^b$ to a putative relation, with $(a,b)$ of maximal total degree occurring in it, proves the linear independence of the $E_{a,b}$.

\medskip
\noindent We claim that for any finite linear combination $v$ of these coefficients one has
$$\gen{v}^{K_\A}=\C[X,Y]v.$$
Indeed, by the Iwasawa decomposition $G(\A)=B_0(\A)K_\A$, cf.\ \cite{grobner-book}, Sect.\ 9.2, a spherical section is determined by its value at the identity. Thus applying any product of the module operators to the family and averaging over $K_\A$ gives $h(s,t)E(\mu)$ for a holomorphic function $h$. On Taylor coefficients this amounts to applying $h(X,Y)$, truncated at the order of $v$. As averaging fixes every $K_\A$-invariant vector, this proves one inclusion. The other follows from the $K_\A$-invariance of $v$.

\subsection{The two representations attached to the orbits}\label{sect:MFMR}
For $B=F,R$ write $m=k+N$, with $N$ as in Sect.\ \ref{sect:arrays} for the respective $B$. Put $\mathcal L_T=\bigotimes_i\det_F S_i$, with $\det_F(0)=F$, and $H_i=\gen{E_{i-1,0}}$. We define
\begin{align*}
v_A&:=E_{0,m}+\sum_{i=1}^k r_i E_{i,m-i}+\sum_{j=1}^N\sigma(a_j)E_{k+j,m-k-j},\qquad A\in\cM_B,\\
M_B&:=\bigoplus_i H_i\otimes_\C V_i^\sigma\ \oplus\bigoplus_{A\in\cM_B}\gen{v_A}\otimes_\C\mathcal L_T^\sigma .
\end{align*}
On the first summands a morphism $f$ acts by $1\otimes f_i^\sigma$. If $f$ induces a $B$-isomorphism on the supports, then $\cM_B$ is the same at both ends and we let $f$ act on the remaining summands by the identity on $\gen{v_A}$ tensored with the induced map of determinant lines. Otherwise we take the zero map on these summands. This assignment is functorial by Sect.\ \ref{sect:supports}. Moreover, as every $H_i$ is non-zero, the first summands already guarantee faithfulness. For $B=F$ the construction makes sense for arbitrary tensors over $F$ and defines the functor $\cF$ of the introduction.

\subsection{Recovering the orbits}\label{sect:recovery}
It remains to show that the information put into $M_B$ can be recovered without knowledge of the above direct sum decomposition. On $M_B^{K_\A}$ the largest degree of a homogeneous polynomial in $X,Y$ acting non-trivially is $m$, since $Y^mv_A=E_{0,0}$. More precisely, it follows from Sect.\ \ref{sect:taylor} that
$$\rk\left(\sum_{j=0}^m c_jX^jY^{m-j}\Big|_{M_B^{K_\A}}\right)
=\#\left\{A\in\cM_B\ \Big|\ c_0+\sum_i r_i c_i+\sum_j\sigma(a_j)c_{k+j}\neq 0\right\}.$$
Indeed, each $v_A$ is mapped to the indicated multiple of $E_{0,0}$, whereas all its translates by monomials of positive degree and all $H_i^{K_\A}$ are annihilated. Hence the irreducible components of the locus where this rank drops are precisely the hyperplanes given by the above linear forms. Normalizing the coefficient of $c_0$ to be one recovers the $r_i$ and the arrays $A$. Subtracting the now known contributions of the $\gen{v_A}^{K_\A}$ from $\rk(X^j|_{M_B^{K_\A}})$, $j\geq 0$, we are left with
$$b_j=\sum_i d_i\max(i-j,0),\qquad\textrm{whence}\qquad d_i=b_{i-1}-2b_i+b_{i+1},$$
since $X$ acts on $H_i^{K_\A}$ by one Jordan block of size $i$. This proves our assertion in view of Sect.\ \ref{sect:arrays}.

\section{Realization in the space of automorphic forms}\label{sect:realization}

\subsection{The remaining summands of the functor}\label{sect:tests}
For each rational prime $p$ we enumerate the triples $\alpha=(\vv,b,Z)$, where $\vv\mid p$, $b\geq 1$ and $Z$ is a tensor on a family of finite, possibly non-free, modules over $A=R/\p_\vv^b$, indexed by $I$. Here $Z$ runs through a set of representatives of the isomorphism classes of such tensors. Denoting by $T_A$ the reduction of $T$ to $A$, we put
$$W_\alpha(T):=\C[\Hom_A(Z,T_A)],\qquad W_\alpha(f)[h]:=[f_A\circ h],$$
where $\C[-]$ denotes the complex vector space freely generated by the indicated set of morphisms. In particular, functoriality is immediate.

\medskip
\noindent We shall distinguish the various $\alpha$ above $p$ by means of Hecke characters $\chi_\alpha$ of $F$, obtained by pulling back even Dirichlet characters of $p$-power conductor via the norm. Denote by $c_\alpha$ the least $j\geq 0$ such that $\chi_\alpha$ is trivial on $\prod_{\vv\mid p}(1+p^j\O_\vv)$, using $\prod_{\vv\mid p}\O_\vv^\times$ for $j=0$. We may and will choose the $c_\alpha$ strictly increasing in each enumeration and $c_\alpha\geq 2$. Indeed, for $j\geq 1$ the simultaneous unit $1+p^j$ has norm $(1+p^j)^{[F:\Q]}\neq\pm1$ in $\Q_p^\times$. Hence an even Dirichlet character of sufficiently large $p$-power modulus detects it. Observe that $c_\alpha$ depends on the entire triple and may well differ from $b$.

\medskip
\noindent Let $\Pi_\alpha$ be the submodule generated by the $K_\infty$-invariant vectors in the induced representation of Sect.\ \ref{sect:taylor} at $\mu^0$, twisting the inducing characters by $(\chi_\alpha,\chi_\alpha^{-1},1,\ldots,1)$. Finally, fix a prime $\ell\mid n$ and a rational prime $q\equiv 1\bmod 2\ell$, unramified in $F$, as we may by Dirichlet's theorem. Pulling back an even character of order $\ell$ modulo $q$ we obtain a Hecke character $\omega$ of $F$ of level exponent one at $q$, by surjectivity of the residue field norms. Put
$$\kappa:=(\omega\circ\det)|_{K_\A}.$$
Since $\omega^n=1$, all summands of \eqref{eq:functor} have trivial central character.

\subsection{Multiplicity in a subquotient of the space of automorphic forms}\label{sect:multiplicity}
We now realize all summands of \eqref{eq:functor}, with their respective multiplicities, in a single subquotient of $\cA(G)$. We consider the families of Eisenstein series of Sect.\ \ref{sect:taylor} for the various tuples of twisting characters introduced above, including the trivial tuple and $(\omega,\ldots,\omega)$. We allow all flat $K_\A$-finite sections. The Taylor coefficients at $\mu^0$ are automorphic forms, cf.\ \cite{grobner-EisRes}, Sect.\ 2, and \cite{grobner-book}, Sect.\ 15.3, p.~225. At our point of absolute convergence we may take the regularizing polynomial $q_{\mu^0}=1$. By the chain rule, each Taylor coefficient in $s,t$ is a finite linear combination of derivatives in the original parameters. For a fixed tuple, the coefficients of total order at most $d$ span an admissible submodule. Indeed, by the product rule, modulo the coefficients of order $<d$ one obtains a quotient of a finite direct sum of copies of the induction at $\mu^0$. Here one uses the admissibility of the local inductions, cf.\ \cite{grobner-book}, Prop.\ 4.30, and the uniqueness of the spherical line at almost all places. The infinitesimal ideal of $\mu^0$ lowers the order and $X,Y$ act as in Sect.\ \ref{sect:taylor}, since the characters used for twisting are trivial at infinity.

\medskip
\noindent Eisenstein summation at $\mu^0$ is injective on the direct sum of the inducing spaces. In fact, in the normalized constant term along $B_0$ the exponent $\mu^0$ is distinct from the other Weyl translates on the split torus, cf.\ \cite{franke}, Sect.\ 5.2, and M\oe glin--Waldspurger, Prop.\ II.1.7, as cited in \cite{grobner-book}, Rem.\ 15.20. Restricting to the diagonal finite units separates the distinct ordered tuples of characters, so that the coefficient of the identity recovers each section on $K_\A$. Applying $X^aY^b$ to a relation among Taylor coefficients, with $a+b$ maximal, reduces the terms indexed by $(a,b)$ to order zero and annihilates all other indices. Descending induction proves directness across the families.

\medskip
\noindent Fix now, solely for the purpose of this realization, bases of the multiplicity spaces. Within one family number the required copies or cyclic summands by $0\leq j<h$ and choose $D$ larger than every index occurring in their generators. Replace each generating coefficient $E_{a,b}$ of the $j$-th summand by
$$E_{a+jD,b+(h-1-j)D}.$$
For $\Pi_\alpha$ we do this for all its $K_\infty$-invariant generators of order zero. On the sum of the submodules so generated the map with components
$$X^{jD}Y^{(h-1-j)D},\qquad 0\leq j<h,$$
has image the desired direct sum. Indeed, its $j$-th component restores the generators of the $j$-th summand and annihilates the generators of every other summand. As these operators commute with the module action, the assertion follows. Taking the direct sum of the above quotient maps over all families realizes \eqref{eq:functor} as a subquotient of $\cA(G)$. More precisely, let $\J\subseteq\cZ(\g_\infty)$ be the kernel of the infinitesimal character at $\mu^0$. Each vector in the source involves only finitely many families and is therefore annihilated by some power of $\J$. This gives the required subquotient of $\cA_{\J}(G)$ in the sense of \cite{grobner-book}, Def.\ 12.6. In the quotient only the two orbit summands retain coefficients of positive order. Hence, for fixed $T$, one power of $\J$ annihilates all of $\Psi(T)$.

\subsection{The two distinguished compact types}\label{sect:types}
A character of $K_\A$ factoring through the determinant can occur in the compact picture only if its restriction to the diagonal units agrees with the tuple of inducing characters there, as is seen by evaluation at the identity. For every $\alpha$ this tuple is non-constant, since $n\geq 3$. Projection onto either of our two $K_\A$-types commutes with passage to subquotients. Indeed, the averaging operator of \cite{grobner-book}, (2.33), applied here to $K_\A$, projects any lift of a vector of the prescribed type to a lift of the same type. The integral is taken in a finite-dimensional $K_\A$-module. By the choice of the generators of Sect.\ \ref{sect:MFMR} we obtain, functorially in $T$,
$$\gen{\Psi(T)^{K_\A}}\cong M_F(T_F),\qquad \gen{\Psi(T)(\kappa)}\cong M_R(T)\otimes(\omega\circ\det).$$
Untwisting commutes with $X$ and $Y$, as $\omega_\infty=1$. In view of Sect.\ \ref{sect:recovery}, this proves the first assertion of our main theorem and, in particular, that $\Psi(T)\cong\Psi(U)$ implies $T\cong_R U$.

\section{Principal congruence subgroups and elementary divisors}\label{sect:levels}

\subsection{Dimensions of spaces of invariant vectors}\label{sect:dimensions}
For each rational prime $p$ write
$$K_{\A_f}=K_{\A_f}^p\times K_p,\qquad
 K_{\A_f}^p=\prod_{\substack{\vv\nmid\infty\\\vv\nmid p}}K_\vv,\qquad
 K_p=\prod_{\vv\mid p}K_\vv.$$
Let $K_p(j)$ be the principal congruence subgroup of $K_p$ modulo $p^j$ for $j\geq 1$ and put $K_p(0)=K_p$. With $B_p=\prod_{\vv\mid p}B_0(F_\vv)$ we put
$$D_j:=[K_p:(B_p\cap K_p)K_p(j)],\qquad E_j(M):=M^{K_\infty K_{\A_f}^p K_p(j)}.$$
For a representation $M$ put $e_j(M)=\dim_\C E_j(M)$ and for an intertwining operator $C$ put $e_j(C)=\rk E_j(C)$. In both cases let
$$\Delta_{p,j}=\frac{e_j}{D_j}-\frac{e_{j-1}}{D_{j-1}},\qquad j\geq 1.$$
Then
\begin{equation}\label{eq:levels}
\begin{aligned}
\Delta_{p,c_\alpha}(\Psi(T))&=\#\Hom_A(Z,T_A),\\
\Delta_{p,c_\alpha}(\Psi(f))&=\#\{f_A\circ h\mid h\in\Hom_A(Z,T_A)\}.
\end{aligned}
\end{equation}
Indeed, $\Pi_\alpha^{K_\infty}$ is the entire finite part of the induction. By normality of $K_p(j)$ one has one free value on each double coset precisely when the inducing character is trivial on $B_p\cap K_p(j)$. Thus a copy of $\Pi_\alpha$ above $p$ contributes $D_j$ for $j\geq c_\alpha$ and zero otherwise. The representations attached to other primes contribute zero. Moreover, at any fixed open compact level only finitely many $\alpha$ occur, since the level contains the full maximal compact subgroups almost everywhere and sufficiently small principal congruence subgroups elsewhere. This also proves the admissibility of $\Psi(T)$.

\medskip
\noindent As for the two remaining summands of \eqref{eq:functor}, take $K_\infty K_{\A_f}^p$-invariants in the filtration of Sect.\ \ref{sect:multiplicity}. The successive quotients are subquotients of finite sums of a single principal series at $p$ for each tuple, the fixed spaces in the other factors having dimension at most one. At each finite place the local principal series is irreducible by the criterion of Bernstein and Zelevinsky, cf.\ \cite{BZ}, Thms.\ 2--3, since the successive gaps exceed one. Thus at every unramified finite place the assertion about the fixed line also follows from \cite{grobner-book}, Prop.\ 7.20(ii). For the exterior tensor product over the places above $p$ one uses density and Schur's lemma. Each constituent contributes $D_j$ for $j\geq 1$ if the tuple is unramified away from $p$, and there is no contribution otherwise. Hence both normalized differences vanish for $j\geq 2$, also on images, by exactness. The distinctness of the $c_\alpha$ and the linear independence of the basis vectors of $W_\alpha(U)$ now imply \eqref{eq:levels}.

\subsection{Reduction modulo prime ideal powers}\label{sect:inversion}
Given a tuple of submodules $D$ of the factors of $Z$, the morphisms having kernels containing $D$ are counted by the test with source $Z/D$. M\"obius inversion on the finite product of the submodule lattices therefore counts morphisms which are injective in each factor. Between free modules of the same format these are precisely the isomorphisms. Dividing by $|\operatorname{Aut}_A(Z)|$ gives the characteristic function of the orbit of $Z$. Even if the format is unknown, equality of all counts gives injections in both directions by taking the two possible targets as sources. This proves the assertion concerning reduction orbits. The Chinese remainder theorem deals with arbitrary non-zero ideals. Moreover, if all reductions at $\vv$ agree up to isomorphism, the sets of changes of bases over $\O_\vv$ identifying the reductions modulo $\p_\vv^b$ are nested, compact and non-empty, since invertible matrices lift to $\O_\vv$. Their intersection gives a local isomorphism.

\subsection{The effect of a morphism}\label{sect:divisors}
Write $r(Z):=\Delta_{p,c_{(\vv,b,Z)}}(\Psi(f))$ and take $Z=T_A$, as recovered above. Adjoin a free copy of $A$ to its $i$-th factor, extending the tensor by zero, and denote the resulting tensor by $Z^{+i}$. A morphism from $Z^{+i}$ to $T_A$ amounts to a morphism from $Z$ and an arbitrary image of the additional generator. Postcomposition acts separately on these two choices. Since $r(Z)>0$ by the identity of $Z$, we obtain, for $Q_\vv=\#(R/\p_\vv)$ and the finite Smith exponents $a_{ij}$ of $f_i$ at $\vv$,
$$\delta_i(b):=\log_{Q_\vv}\frac{r(Z^{+i})}{r(Z)}
=\log_{Q_\vv}|\im(f_i\bmod\p_\vv^b)|=\sum_j\max(b-a_{ij},0).$$
Setting $\delta_i(0)=0$, we see that $\delta_i(b)-\delta_i(b-1)$ counts the $a_{ij}<b$. The ambient dimensions supply the zero part. All these ranks are unchanged under automorphisms of the source and the target. In particular, if $\Psi(f)$ is invertible, the first summands in Sect.\ \ref{sect:MFMR} give equality of the dimensions and each $W_\alpha(f)$ is invertible. The above ratios then agree with those of the source identity, whence every reduction of $f_i$ is invertible. Hence $\det f_i$ is a unit for every $i$ and the inverse tuple takes $U$ to $T$.

\begin{ex}
Returning to the example of the introduction, consider the morphism obtained by applying $\operatorname{diag}(1,p^m)$ to one factor of $I_2$. For this factor $\delta_i(b)=b+\max(b-m,0)$. Thus the first differences change from one to two at $b=m+1$, whereas the rational summand takes this morphism to an isomorphism for every $m$.
\end{ex}

\section{Three obstructions in the full image of the functor}\label{sect:obstructions}

\noindent Put $M_T:=\Psi(T)$. The full subcategory of $\Aut(G)$ on the objects $M_T$ exhibits three obstructions concerning morphisms, tensor products and archimedean functionals, respectively. We denote by $\triv$ the unit tensor on $k$ copies of $R$ and by $TU$ the product obtained by tensoring the corresponding factors.

\begin{prop}\label{prop:full}
The functor $\Psi$ is never full. Moreover, its image on morphisms cannot be characterized by a condition invariant under independent automorphisms of the source and the target.
\end{prop}
\begin{proof}
Every set of morphisms in $\Tcat_I(R)$ is at most countable. On the other hand, $M_T\neq 0$ even for $T=0$, by Sect.\ \ref{sect:MFMR}. Hence $\C\,{\rm id}_{M_T}\subseteq\operatorname{End}_{\Aut(G)}(M_T)$ precludes fullness. Any condition as in the statement, satisfied by the identity, would also be satisfied by $c\,{\rm id}_{M_T}$ for every $c\in\C^\times$, which proves the second assertion.
\end{proof}

\begin{prop}[The Eckmann--Hilton obstruction]\label{prop:unit}
There is no monoidal structure on the full subcategory on the $M_T$ such that $M_T\star M_U\cong M_{TU}$ for all $T,U$. The same holds for any subcategory on these objects containing all their ambient isomorphisms. In particular, $\Psi$ cannot be strongly monoidal into its full image.
\end{prop}
\begin{proof}
The unit object would necessarily be isomorphic to $M_{\triv}$, as is seen by multiplying it by $M_{\triv}$. By the Eckmann--Hilton argument the endomorphisms of the unit commute. Indeed, $a\star 1$ and $1\star b$ commute by bifunctoriality and correspond to $a$ and $b$ under the coinciding unit constraints.

\medskip
\noindent Let now $A=R/\p_\vv^b$ and enlarge the first factor of $\triv_A$ by a free summand $A$, replacing $1$ by $(1,0)^t$. Denote the resulting tensor by $Z$. All rows $(1,a)$, $a\in A$, together with the identity maps on the remaining factors, give distinct morphisms $Z\ra\triv_A$. Hence in \eqref{eq:functor} the multiplicity space of $\Pi_\alpha$, $\alpha=(\vv,b,Z)$, has dimension $d=\dim_\C W_\alpha(\triv)\geq |A|\geq 2$. The corresponding endomorphism algebra contains a copy of $M_d(\C)$. In particular, two non-commuting elements of $\GL_d(\C)$, extended by the identity on the complement, give two non-commuting automorphisms of $M_{\triv}$.
\end{proof}

\begin{rem*}
For $k\geq 2$ the direct sum of two copies of $\triv$ in disjoint blocks is the diagonal tensor $D_I(2)$ of Sect.\ \ref{sect:geometry}. It cannot be obtained from $\triv_A$ by a morphism over $A$. Indeed, modulo the maximal ideal its first flattening has rank two, whereas the image of a pure tensor has rank at most one. The difference \eqref{eq:levels} for $Z=\triv_A$ therefore vanishes on $M_{D_I(2)}$ and is positive on $M_{\triv}\oplus M_{\triv}$. This excludes the ordinary direct sum of representations as a realization of this operation.
\end{rem*}

\begin{prop}\label{prop:arch}
The archimedean functionals of \cite{ADL}, Thm.\ A.1, do not descend to the isomorphism classes $[M_T]$, even in distribution.
\end{prop}
\begin{proof}
At a single point the inclusion along a unit vector and orthogonal projection onto it are contractions in opposite directions. Thus the scalar rule forces $P_{\vv,\lambda}(x)=\lambda\log\nu_\vv(x)=\lambda\log\|x\|_2$. Over $\Q(i)$ the two vectors $(1,0)^t$ and $(1,m)^t$, $0\neq m\in\Z$, differ by an integral unimodular shear. Their evaluations have point masses at $0$ and $\tfrac{\lambda}{2}\log(1+m^2)$, respectively.
\end{proof}

\noindent Adelic comparison uses operations on indexed isomorphism classes. For given factors and positions the operations
$$[M_T]\star[M_U]=[M_{TU}],\qquad [M_T]\boxplus_S[M_U]=[M_{T\oplus_S U}]$$
are well defined, as follows by taking tensor products and direct sums of changes of bases. The same applies to regrouping and extension of scalars. At the finite places every unimodular map and its inverse are integral. Hence the local values of Sect.\ \ref{sect:geometry} descend. At infinity the minimum of Sect.\ \ref{sect:height} descends.

\medskip
\noindent Even the existence of a restriction $X\ra Y$ over $\Qb$ can be tested by \eqref{eq:levels}. For integral $X,Y$, grouped according to their positions, it is equivalent to positivity of \eqref{eq:levels} with source $X\bmod\p_\vv$ and target $Y$ for infinitely many $\vv$. In fact, a restriction is defined over a finite extension and reduces at almost all primes splitting completely in its Galois closure over $F$. There are infinitely many such primes by Chebotarev's theorem. Conversely, if the polynomial equations for the restriction have no solution over $\Qb$, the Nullstellensatz expresses $1$ in their ideal over $F$. Clearing denominators excludes all but finitely many primes.

\section{Simultaneous adelic comparison}\label{sect:comparison}

\subsection{Geometric and local tensor functionals}\label{sect:geometry}
We now allow the number of factors to vary and attach to the $i$-th factor a point $x_i\in\R^2$. We denote the family of these points by $\xx$ and group together all factors attached to the same point. In taking a product we tensor the corresponding spaces at each point, inserting one-dimensional factors whenever necessary. If $S$ is a finite non-empty set of points containing all non-trivial factors, the direct sum on $S$ is formed by taking the direct sum of the spaces at {\it each} point of $S$ and adding the images of the tensors under the corresponding inclusions. Insertion and removal of trivial factors will be understood throughout. In particular, we may use an auxiliary point for a scalar.

\medskip
\noindent Let $w=W(S)$ be half the perimeter of the convex hull of $S$, i.e., the length for a segment and zero for a point. For $\emptyset\neq A\subseteq S$ we write
$$D_A(r):=\sum_{j=1}^r\bigotimes_{a\in A}e_j,\qquad
\soft_w(t_1,\ldots,t_s):=
\begin{cases}w\log\sum_{j=1}^s e^{t_j/w}&\textrm{if }w>0,\\
\max_j t_j&\textrm{if }w=0.\end{cases}$$
Following \cite{Sim}, Def.\ 1.2, a tensor functional takes finite real values on non-zero tensors and the value $-\infty$ at zero, is compatible with the above identifications, is additive on products and takes the value $\soft_{W(S)}(t_1,\ldots,t_s)$ on a direct sum on $S$ of tensors of values $t_1,\ldots,t_s$. For a place $u$ of $\Qb$ above a rational prime $p$ the absolute value $\nu_u$ is defined by $\nu_u|_F=\nu_{u|_F}$ for each number field $F\subset\Qb$. This is consistent in towers by Sect.\ \ref{sect:height}. We distinguish the following two cases.
\begin{enumerate}
\item A {\it geometric tensor functional} $H$ over $\Qb$ vanishes on non-zero scalars, is homogeneous of degree one in the positions and does not increase under linear maps at the individual points.
\item A {\it local tensor functional} $P$ over $F$ or $\Qb$ at a finite place $\vv$ takes a non-zero scalar $a$ to $\log\nu_\vv(a)$ and does not increase under linear maps integral at $\vv$. We impose no homogeneity condition on $P$.
\end{enumerate}
In either case $D_A(r)$ has value $W(A)\log r$, being the direct sum of $r$ copies of the unit on $A$. In particular, moving a factor of dimension $r$ a distance $l$ changes the value by at most $l\log r$. Indeed, tensor with the diagonal tensor of size $r$ at the initial and final points, contract the two factors at the initial point and then argue in the opposite direction.

\subsection{Statement of the comparison theorem}\label{sect:statement}
We use the topology of pointwise convergence of the absolute values $\nu_u$ and the functionals $P$. All measures occurring below are Radon measures. For a non-zero integral tensor $T$ we write $M=[\Psi_{F,I}(T)]$, keeping $F,I$ and $\xx$ understood.

\begin{thm}\label{thm:sim}
Under the assumptions of Sect.\ \ref{sect:input} there exists a geometric tensor functional $H$ on $\Qb$ and for each prime $p$ a probability measure $\mu_p$ on the pairs $(u,P)$ consisting of a place $u\mid p$ of $\Qb$ and a local tensor functional at $u$, with the following properties. For every number field $F\subset\Qb$ the restriction of $u$ to $F$ has distribution $(\beta_\vv)_{\vv\mid p}$. For every $(u,P)$ in the support of $\mu_p$ put
$$P_\lambda(T;\xx):=\lambda P(T;\xx/\lambda),\qquad \lambda>0.$$
Then $P_\lambda$ is a local tensor functional at scale $\lambda$, i.e., with scalar rule $\lambda\log\nu_u(\cdot)$, depending continuously on $\lambda$ on every non-zero tensor. For every non-zero integral $T$ and every $\lambda>0$ one has
$$P_\lambda(T)\leq H(T),\qquad
0\leq\sum_p\int\big(H(T)-P_\lambda(T)\big)\,d\mu_p(u,P)
\leq\lambda h_R(M)\leq\lambda h_\infty(T).$$
The first inequality holds on the entire support, simultaneously for all $T$, $\xx$ and $\lambda$.
\end{thm}

\noindent We write $\mu_{F,\vv}$ for the conditional distribution of $P|_F$ given $u|_F=\vv$. The assertion of Thm.\ \ref{thm:sim} is precisely the assertion of \cite{Sim}, Thm.\ 1.3, on integral tensors, expressed in terms of our automorphic isomorphism classes. In fact, $H$ is constant on the $F$-orbit and $P_\lambda$ on the $R$-orbit by Sect.\ \ref{sect:obstructions}. Applying the estimate with $h_\infty$ to every integral representative therefore already gives the estimate with $h_R$. Observe also that in order to recover the reduction orbit of $TU$ it suffices to multiply any two representatives of the reduction orbits obtained from \eqref{eq:levels} over the residue class ring.

\subsection{The arithmetic input}\label{sect:input}
For a non-zero tensor $X$ over $F$ and a place $\vv$ of $F$, finite or infinite, put
$$c_\vv(X):=\inf_{\eta>0}\liminf_{m\ra\infty}
\inf_{\substack{Z\ {\rm over}\ F\\H(Z)\leq m(H(X)-\eta)}}
\frac{1}{m}\log\nu_\vv(X^m-Z),$$
where $Z$ is of the same format as $X^m$, with no restriction on its height and with $Z=0$ allowed. We use the existence of one $H$ as above such that, for every $F$, $X=TD$ with $T\neq 0$ over $F$ and $D=\prod_j D_{A_j}(r_j)$, one has
\begin{equation}\label{eq:residual}
\sum_\vv\beta_\vv c_\vv(X)\geq\frac{1}{2}\sum_j\log r_j.
\end{equation}
The sum converges. The sets $A_j$ may overlap or be repeated and we allow the empty product.

\medskip
\noindent For the precise dependence on the arithmetic results we refer to Rodgers \cite{R}. Starting with the input of Alp\"oge, Anonymous and Claude in Prop.\ 6.2, Thms.\ 7.1 and 2.2 of \cite{R} give the rational inequality (2.3) {\it ibidem}. Props.\ 4.3 and 4.5 furnish a single homogeneous extension to $\Qb$ and Thm.\ 4.6 gives \eqref{eq:residual} with the convention of (3.5) {\it ibidem}. The estimate with the factors $D_{A_j}(r_j)$ is stronger than the unlabelled congruence estimate used in \cite{PM} and allows us to dispense with the separate arguments for segments and polygons there. We shall adapt \cite{R}, Lems.\ 4.1--4.2, in Sect.\ \ref{sect:maxima}. Neither \cite{R}, Thm.\ 3.3, nor \cite{Sim}, Thm.\ 1.3, is used as an input.

\section{A local estimate in terms of principal congruence subgroups}\label{sect:local}

\noindent Fix a finite place $\vv$ and a uniformizer $\varpi_\vv$ of $F_\vv$. With the conventions of Sect.\ \ref{sect:height} we have
$$\ell_\vv:=-\log\nu_\vv(\varpi_\vv)
=\frac{\log {\rm N}\p_\vv}{n_\vv},\qquad
\beta_\vv\ell_\vv=\frac{\log {\rm N}\p_\vv}{[F:\Q]}.$$
For $X$ integral at $\vv$ and $b\geq 1$ define
\begin{equation}\label{eq:lifts}
g_b(X):=\inf_{Z\equiv X\bmod\p_\vv^b}H(Z),\qquad
B(X):=\sup_{b\geq 1}\{g_b(X)-(b-1)\ell_\vv\}.
\end{equation}
The infimum is taken over lifts defined over $F$ and integral at $\vv$. For the zero residue class $g_b=-\infty$. We use the convention $\log 0=-\infty$.

\medskip
\noindent For integral $X$ the infimum is unchanged if one takes all globally integral lifts of the {\it orbit} of the reduction. Indeed, a change of bases over the residue class ring lifts to a change of bases over the localization $R_{\p_\vv}$. We may clear the remaining denominators by a scalar congruent to one modulo $\p_\vv^b$, by the Chinese remainder theorem. Neither operation changes $H$. Thus, for fixed format, $e^{g_b}$ is a linear combination of the differences \eqref{eq:levels}, whose coefficients depend on $H$ on the rational orbits. Moreover, $\nu_\vv(X)$ is determined by the levels at which the reduction vanishes.

\begin{lem}\label{lem:local}
For $X\neq 0$ integral at $\vv$ the limit $p_\vv(X):=\lim_{m\ra\infty}B(X^m)/m$ exists and is independent of the insertion of trivial factors. Extended by the scalar rule, $p_\vv$ is subadditive on products, satisfies $p_\vv(X^m)=mp_\vv(X)$ and does not increase under maps integral at $\vv$. Furthermore,
$$\log\nu_\vv(X)\leq p_\vv(X)\leq H(X)+\log\nu_\vv(X),\qquad
p_\vv\Big(\sum_i X_i\Big)\leq\soft_w\big(p_\vv(X_i)\big).$$
For integral $X$ one has $c_\vv(X)\leq p_\vv(X)-H(X)$.
\end{lem}
\begin{proof}
On a fixed set of points $S$ consider
$$C(X):=\inf_{X=\sum_i Z_i}\soft_w\big(H(Z_i)+\log\nu_\vv(Z_i)\big),$$
where we take all finite decompositions over $F$. The ultrametric inequality and the decomposition with one term give the two bounds for $C$ in place of $p_\vv$, since projection onto a non-zero coefficient gives $H\geq 0$ off zero. Joining decompositions gives the sum estimate and multiplying them gives subadditivity on products. In particular, $C(X^m)/m$ has a limit. Monotonicity and the scalar rule follow immediately. We shall repeatedly use the fact that the ordinary sum of tensors is obtained from their direct sum by applying at each point the integral map adding the blocks.

\medskip
\noindent Write $a=-\log\nu_\vv(X)/\ell_\vv$, $Y=X^m$ and $L=ma+1+\lfloor mH(X)/\ell_\vv\rfloor$. In calculating $B(Y)$ it suffices to consider $b\leq L$, since $b=ma+1$ gives at least $-ma\ell_\vv$ and $Y$ itself is a lift at every level. We claim that
$$B(Y)\leq C(Y)\leq B(Y)+w\log(2(L+1)).$$
Indeed, in any decomposition of $Y$ omit the summands of norm at most $e^{-b\ell_\vv}$. The sum of the remaining terms is an integral lift at level $b$, even if the individual terms have denominators, and each of their logarithmic norms is at least $-(b-1)\ell_\vv$. Applying the ordinary sum estimate for $H$ proves the first inequality.

\medskip
\noindent For the converse choose lifts $Z_b$ with $H(Z_b)\leq\min(H(Y),g_b(Y)+\epsilon)$, taking zero on zero classes. Put $Z_0=0$ and $Z_{L+1}=Y$. For $1\leq b\leq L+1$ we have $\log\nu_\vv(Z_b-Z_{b-1})\leq -(b-1)\ell_\vv$. For $b\leq L$, monotonicity of $g_b$ in $b$ and the ordinary sum estimate give
$$H(Z_b-Z_{b-1})\leq g_b(Y)+\epsilon+w\log 2.$$
For the last difference use $H(Y)-L\ell_\vv\leq -ma\ell_\vv$. Applying the definition of $C$ to the telescoping sum for $Y$ and letting $\epsilon$ tend to zero proves the claim.

\medskip
\noindent Dividing by $m$ and recalling that $L=O(m)$ proves the asserted limit formula. Trivial factors do not affect \eqref{eq:lifts}. The scalar rule deals with denominators and passing to subsequences gives the assertion on powers. In order to obtain the sum estimate, expand $(X+Y)^m$ into words and use $C(X^j)\leq j(p_\vv(X)+\epsilon)+O(1)$ and the analogous estimate for $Y$. Applying the binomial theorem after exponentiation and dividing the logarithm by $m$ proves the assertion, on letting $\epsilon$ tend to zero. For $w=0$ one takes the maximum instead.

\medskip
\noindent Finally, let $d=H(X)-p_\vv(X)>0$. For $0<2\epsilon<d$ and $b=\lfloor m(d-2\epsilon)/\ell_\vv\rfloor$, \eqref{eq:lifts} gives $g_b(X^m)\leq m(H(X)-2\epsilon)+o(m)$. Hence for sufficiently large $m$ we may choose lifts of value at most $m(H(X)-\epsilon)$ with errors of logarithmic norm at most $-b\ell_\vv$. It follows that $c_\vv(X)\leq -d+2\epsilon$. Letting $\epsilon$ tend to zero proves the assertion. If $d=0$ take $Z=0$.
\end{proof}

\begin{rem}
For integral $X,Y$, positivity of \eqref{eq:levels} from $X\bmod\p_\vv^b$ to $Y\bmod\p_\vv^b$ for every $b$ is equivalent to the existence of a restriction over the completed valuation ring, by compactness of the nested solution sets. This suffices for monotonicity of $P$. Indeed, lift the maps at each level to $R$. Their images of $X$ tend to $Y$, and the assertion follows from the continuity estimate in Sect.\ \ref{sect:continuity}. No descent of a morphism from the completion to $F$ is required.
\end{rem}

\section{The local maximum and a criterion for simultaneous comparison}\label{sect:maxima}

\subsection{The global inequality}\label{sect:global}
Let $\cD$ consist of all products of binary labels $D_A(2)$ on arbitrary non-empty finite sets $A$, including the empty product. Put
$$q_\vv(X):=\inf_{D\in\cD}\big(p_\vv(XD)-H(D)\big).$$
For an integral tensor $T\neq 0$ and a finite set $\Sigma$ of finite places, Lem.\ \ref{lem:local} and \eqref{eq:residual} applied to $X=TD$ give
$$\sum_{\vv\in\Sigma}\beta_\vv\big(H(TD)-p_\vv(TD)\big)\leq h_\infty(T).$$
Indeed, the omitted finite places contribute $c_\vv(TD)\leq 0$. At infinity one has $c_\vv(TD)\leq\log\nu_\vv(TD)$ by taking $Z=0$, and the contribution of the labels cancels the right hand side of \eqref{eq:residual}, since $\nu_\vv(D)=\prod_j\sqrt{r_j}$ there. Taking $T=1$ gives $p_\vv(D)=H(D)$ at every finite place. Projecting $X$ onto a coefficient of largest $\vv$-adic absolute value, we obtain
$$H(D)+\log\nu_\vv(X)\leq p_\vv(XD)\leq p_\vv(X)+H(D).$$
By the second inequality, multiplying $D$ by further labels can only decrease $p_\vv(XD)-H(D)$. Hence, given $\epsilon>0$, we may choose a {\it single} $D$ for which the infimum defining $q_\vv(T)$ is attained up to $\epsilon$ at every $\vv\in\Sigma$. It suffices to take the product of the individual choices. Letting $\epsilon$ tend to zero and minimizing over the integral orbit of $T$, which leaves $p_\vv$ and $q_\vv$ unchanged, yields
\begin{equation}\label{eq:global}
\sum_{\vv\in\Sigma}\beta_\vv\big(H(T)-q_\vv(T)\big)\leq h_R([\Psi(T)]).
\end{equation}

\subsection{A necessary and sufficient condition}\label{sect:criterion}
For a given $H$ the existence of the measures of Thm.\ \ref{thm:sim} is equivalent to the following inequalities, for every $F$, every integral $T\neq 0$, every finite set $\Sigma$ of finite places and every $D\in\cD$,
\begin{equation}\label{eq:criterion}
\sum_{\vv\in\Sigma}\beta_\vv\big(H(TD)-p_\vv(TD)\big)\leq h_R([\Psi(T)]).
\end{equation}
In fact, the arithmetic estimate \eqref{eq:residual} was only used to establish \eqref{eq:criterion}, upon minimizing over the integral orbit. Starting from \eqref{eq:criterion} we obtain \eqref{eq:global} by the preceding argument. Sufficiency will therefore follow from Prop.\ \ref{prop:support} and the proof of Thm.\ \ref{thm:sim} in Sect.\ \ref{sect:laws}.

\medskip
\noindent Conversely, let $P$ be the restriction to $F$ of a functional in the support of the measure in Thm.\ \ref{thm:sim} above $\vv$. Dividing any non-zero tensor by a coefficient of largest $\vv$-adic absolute value and clearing the remaining denominators by a $\vv$-unit gives $P\leq H+\log\nu_\vv$. Applying this inequality to the terms in the decompositions of powers used in the proof of Lem.\ \ref{lem:local} gives $P\leq p_\vv$. In particular,
$$P(T)+H(D)=P(TD)\leq p_\vv(TD).$$
Taking expectations at scale one now proves \eqref{eq:criterion}. Observe that the latter only involves $H$, the operations of Sect.\ \ref{sect:obstructions}, the minimum height and the principal congruence levels through \eqref{eq:lifts}.

\subsection{Attainment of the local maximum}\label{sect:attainment}
We shall need the following more precise version of the local estimate.

\begin{prop}\label{prop:support}
Let $\cX_\vv$ be the space of local tensor functionals over $F$ at $\vv$ satisfying $P\leq H+\log\nu_\vv$. Then $\cX_\vv$ is compact and non-empty and for every non-zero tensor $X$ we have
$$\max_{P\in\cX_\vv}P(X)=q_\vv(X).$$
\end{prop}
\begin{proof}
The preceding argument shows that $P\leq p_\vv$, whence $P\leq q_\vv$ by additivity on products. Projection onto a coefficient gives the lower bound $\log\nu_\vv$. The defining conditions are closed in the product of the compact intervals $[\log\nu_\vv(Y),H(Y)+\log\nu_\vv(Y)]$, indexed by the non-zero tensors $Y$. It remains to construct, for a given $X$, a functional attaining $q_\vv(X)$.

\medskip
\noindent Fix first a finite set $S$ containing the points of $X$ and denote by $r$ the function obtained by restricting the infimum defining $q_\vv$ to products of labels supported on subsets of $S$. We consider $r$ on tensors on $S$. The two bounds, monotonicity and the scalar rule are preserved. For a sum we may use the same product of labels for all summands, as in Sect.\ \ref{sect:global}. For a product we multiply the two choices of labels. This proves the sum estimate and subadditivity on products for $r$. Furthermore,
$$p_\vv(Y^mD)-H(D)\geq p_\vv(Y^mD^m)-mH(D)=m\big(p_\vv(YD)-H(D)\big).$$
Using also the choices $D^m$ shows that $r(Y^m)=mr(Y)$. For every allowed product of labels $D$ we have $r(YD)=r(Y)+H(D)$, since in taking the infimum we may restrict ourselves to products divisible by $D$.

\medskip
\noindent We now follow the argument of \cite{R}, Lem.\ 4.1. Starting with $V=X$, we replace $r(Y)$ by
$$r_V(Y):=\lim_{j\ra\infty}\big(r(V^jY)-jr(V)\big).$$
By subadditivity the sequence decreases and projection of $Y$ onto a largest coefficient bounds it below by $\log\nu_\vv(Y)$. To see subadditivity on products, write $V^{2j}Y_1Y_2=(V^jY_1)(V^jY_2)$. Passing to the subsequence $mj$ proves the assertion on $m$-th powers. The sum estimate follows by multiplying each summand by the same $V^j$ and subtracting $jr(V)$. Shifting $j$ by one gives $r_V(VY)=r(V)+r_V(Y)$. Additivity against any factor already having this property is preserved, as is its value. As $F$ is countable, we may repeat this procedure for an enumeration of all non-zero arrays on $S$ and take the decreasing pointwise limit $P_S$. Each fixed factor is eventually additive against every other factor. Thus $P_S$ is additive on products, has the prescribed values on the binary labels and satisfies $P_S(X)=r(X)\geq q_\vv(X)$.

\medskip
\noindent For completeness, we verify the direct sum rule also for every non-empty subset $A$ of $S$, cf.\ \cite{R}, Lem.\ 4.2. Comparing $D_A(q)^m$ by projections with the diagonal tensors of the two consecutive powers of two bounding $q^m$ and dividing by $m$ gives $P_S(D_A(q))=W(A)\log q$. Consider now the $m$-th power of a direct sum on $A$ of $s$ non-zero tensors $Y_i$. The part in which $Y_i$ occurs $k_i$ times is integrally equivalent to
$$\left(\prod_iY_i^{k_i}\right)D_A\left(\frac{m!}{\prod_i k_i!}\right).$$
Indeed, at every point of $A$ the block indices determine the whole word of length $m$, so the factors may be sorted reversibly by retaining this word as an additional label. Projection onto any such part gives a lower bound. Conversely there are at most $(m+1)^s$ parts, so the sum estimate gives an upper bound exceeding their largest value by at most $W(S)s\log(m+1)$. By the multinomial theorem the largest value divided by $m$ tends to $\soft_{W(A)}(P_S(Y_i))$, with the maximum if $W(A)=0$. This proves the assertion on $S$.

\medskip
\noindent Finally, let $S$ increase with respect to inclusion, filling the missing coordinates arbitrarily in their compact intervals. Every finite number of the required identities and inequalities is eventually satisfied. Hence a cluster point belongs to $\cX_\vv$ and takes at $X$ a value at least $q_\vv(X)$. The reverse inequality was proved at the beginning.
\end{proof}

\section{Proof of the simultaneous comparison theorem}\label{sect:laws}

\begin{proof}[Proof of Thm.\ \ref{thm:sim}]
Let us first fix $F$ and take finitely many non-zero integral tensors $T_i$, each with a finite set of finite places. We may replace all these sets by their union $\Sigma$, since all losses are non-negative. As the Radon probability measures $\mu_\vv$ on $\cX_\vv$ vary, the vectors with coordinates
$$a_i=h_R([\Psi(T_i)])-\sum_{\vv\in\Sigma}\beta_\vv
\left(H(T_i)-\int P(T_i)\,d\mu_\vv(P)\right)$$
form a compact convex set. For $n_i\in\Z_{\geq 0}$ with positive sum put $V=\prod_i T_i^{n_i}$. Choosing at every $\vv$ a maximizer for $V$ as in Prop.\ \ref{prop:support}, we obtain by additivity and \eqref{eq:global}
$$\max_\mu\sum_i n_i a_i
=\sum_i n_i h_R([\Psi(T_i)])-\sum_{\vv\in\Sigma}\beta_\vv\big(H(V)-q_\vv(V)\big)\geq 0.$$
Indeed, taking the product of minimizing representatives gives $h_R([\Psi(V)])\leq\sum_i n_i h_R([\Psi(T_i)])$. By homogeneity and continuity the same inequality for the maximum holds for arbitrary non-negative real weights. Hence strict separation from the closed positive orthant is impossible. By compactness there is a single family of measures satisfying all the inequalities over $F$.

\medskip
\noindent Let now $E/F$ be a finite extension. Given a family over $E$, we obtain one over $F$ by putting
$$\mu_{F,\vv}:=\sum_{\ww\mid\vv}\frac{\beta_\ww^E}{\beta_\vv^F}
          (\res_{\ww/\vv})_*\mu_{E,\ww},$$
where $\res_{\ww/\vv}$ denotes restriction of functionals and the superscripts on the local weights indicate the respective base fields. Restriction preserves the local rules and the height inequality persists, since $h_\infty$ is unchanged and $h_{\O_E}$ can only decrease. These maps compose in towers. Along a tower exhausting $\Qb$ any finite collection of compatibility conditions is satisfied by restriction from its highest member. Compactness gives a compatible family, hence measures over every number field.

\medskip
\noindent Above a given $p$ assign mass $\beta_\vv$ to $\vv\mid p$ and use the conditional measure $\mu_{F,\vv}$. Restriction from the highest member gives consistent finite joint distributions. By density of continuous cylinder functions and the Riesz representation theorem these define a probability measure on the compact product supported on compatible sequences. Such a sequence defines a place and a functional over $\Qb$. Each closed condition of full measure contains the entire support. Finally, apply the scaling of Thm.\ \ref{thm:sim} and the homogeneity of $H$. Continuity in $\lambda$ follows from the estimate for moving a factor in Sect.\ \ref{sect:geometry}, and monotone convergence gives the assertion for the sum over all primes.
\end{proof}

\subsection{Approximation at finite levels}\label{sect:continuity}
The dimensions in \eqref{eq:levels} yield simultaneous approximations to the values of a fixed local functional $P$ on any finite set of non-zero integral tensors. For a format with $N$ coefficients and $w=W(S)>0$ put $J_P(X)=\exp(P(X)/w)$, with $J_P(0)=0$. Applying the ordinary sum estimate in both directions and expanding in the coordinate tensors yields
$$|J_P(X)-J_P(Y)|\leq J_P(X-Y)\leq N\nu_\vv(X-Y)^{1/w}.$$
If $X$ and $Y$ are in the same orbit modulo $\p_\vv^b$, we may change bases by invertible $\vv$-integral lifts. The oscillation on this orbit is therefore at most $Ne^{-b\ell_\vv/w}$, uniformly in $P$. Evaluating on one lift per orbit gives uniform approximations on integral tensors by linear combinations of \eqref{eq:levels}. For $w=0$ we have $e^{P(X)}=\nu_\vv(X)$ and may truncate the valuation. For any fixed finite list of non-zero tensors the bound $P(X)\geq\log\nu_\vv(X)$ permits taking logarithms and joint averages in the limit. The coefficients depend on the functional or its distribution. The same estimate extends each functional uniquely to $F_\vv$ by continuity, the assertion on integral maps following by density.

\section{An improvement for products of shared labels}\label{sect:labels}

\noindent For a particular class of tensors the two heights introduced in Sect.\ \ref{sect:height} occur together in the upper bound. In this case we can dispense altogether with the passage to expectation. Let the $x_i\in\R^2$ be pairwise distinct and let $A_e\subseteq I$ be possibly overlapping subsets of cardinality at least two. Identifying $A_e$ with the corresponding set of points, put
$$D=\prod_e D_{A_e}(q_e),\qquad Q=\prod_e q_e,\qquad
n_i=\prod_{e:\,i\in A_e}q_e,\qquad c=\sum_e W(A_e)\log q_e.$$

\begin{prop}\label{prop:labels}
Let $T$ be an integral tensor such that $T_F=(\bigotimes_i g_i)D$ for injections $g_i:F^{n_i}\hra F^{d_i}$. Then $h_F(T)=\frac12\log Q$. Moreover, for every finite set $\Sigma$ of finite places, every $\lambda>0$ and every choice of local tensor functionals $P_{\vv,\lambda}$ at scale $\lambda$ as in Sect.\ \ref{sect:geometry}, we have
$$0\leq\sum_{\vv\in\Sigma}\beta_\vv\big(H(T)-P_{\vv,\lambda}(T)\big)
\leq\lambda\big(h_R(T)-h_F(T)\big).$$
In particular, we do not require the $P_{\vv,\lambda}$ to lie in the support of the measures of Thm.\ \ref{thm:sim}.
\end{prop}
\begin{proof}
Choosing left inverses for the $g_i$ gives $H(T)=H(D)=c$. More explicitly, the rank $r_C$ of the flattening across $C\mid I\setminus C$ is the product of the $q_e$ for which $A_e$ meets both parts. This follows by multiplicativity and the existence of the left inverses. For $C=\{i\mid x_i\cdot(\cos\theta,\sin\theta)\leq t\}$, Cauchy's perimeter formula applied to each $A_e$ gives
$$c=\frac14\int_0^{2\pi}\int_\R\log r_C\,dt\,d\theta.$$
Hence $c$ depends only on the rational orbit and the positions.

\medskip
\noindent Let now $U$ be an arbitrary integral representative of this rational orbit. Denote the corresponding injections again by $g_i$ and put $u_\vv=\sum_i n_i^{-1}\log\nu_\vv(\bigwedge^{n_i}g_i)$, using $\nu_\vv$ on the maximal minors. At a finite place $\vv$ we abbreviate $P=P_{\vv,\lambda}$ and claim that
$$c+\lambda u_\vv\leq P(U)\leq c+\lambda\log\nu_\vv(U)\leq c.$$
Indeed, $f(t)=P_{\vv,\lambda}(U;t\xx)$ is convex by the lemma on joint convexity of placement in \cite{ERH}, Sect.\ 4. Grouping all factors at one point gives $f(0)=\lambda\log\nu_\vv(U)$ and clearing denominators in the $g_i$ gives $f(t)\leq tc+O(1)$. By convexity $f(1)-f(0)\leq (f(t)-f(0))/t$ for $t>1$, proving the upper bound as $t\ra\infty$.

\medskip
\noindent For the lower bound choose distinct weights at each point, with the sum of the weights over all points equal to zero for each assignment of labels. To do so, choose for each $e$ non-zero integers $a_{i,e}$, $i\in A_e$, with sum zero. At $i$ give the tuple of letters $(j_e)_{e:\,i\in A_e}$ weight $\sum_{e:\,i\in A_e}a_{i,e}j_e B^e$, numbering the labels and choosing the integer $B$ sufficiently large. Order the tuples by increasing weight. By invertible row operations over $\O_\vv$ we may bring each $g_i$ into upper triangular form above zero rows, choosing a pivot of maximal $\nu_\vv$-value in the remaining part of each column. The product of the $\nu_\vv$-values of the pivots equals the norm of the maximal minors, which is invariant under these operations.

\medskip
\noindent For $Q\mid l$ project the transformed $U^{\otimes l}$ onto those words in which every letter at $i$ occurs $l/n_i$ times. By averaging over all assignments, their total weight is zero. Every strictly triangular contribution lowers the weight, so only diagonal terms survive. Thus the projection equals the corresponding projection of $D^{\otimes l}$ multiplied by a scalar $c_l$ with $\log\nu_\vv(c_l)=lu_\vv$, each pivot occurring $l/n_i$ times at $i$. For $l=Q$ the projection of $D^{\otimes Q}$ has a unit entry, as one sees by listing all assignments once. Integrality of $U$ therefore gives $u_\vv\leq 0$.

\medskip
\noindent Decompose $D^{\otimes a}$ according to the letter counts at each point. Among the at most $(a+1)^{\sum_i n_i}$ terms one has value at least $ac-O(\log a)$ by the ordinary sum estimate. Take the product of its translates under the group of all cyclic shifts of the labels, of order $Q$. By transitivity the resulting counts are uniform. For $l=aQ$ this product is a further projection of the uniform component considered above, obtained by prescribing the counts in each block. Hence $lP(U)\geq lc+\lambda lu_\vv-O(\log l)$, proving the lower bound on letting $a\ra\infty$.

\medskip
\noindent At an archimedean place write $g_i=V_i e^{B_i}$ with $V_i$ isometric and $B_i$ self-adjoint. For $\xi=D/\sqrt Q$ and $B=\sum_i B_i^{(i)}$, where the superscript denotes the factor on which $B_i$ acts, we have
$$\<B\xi,\xi\>=\sum_i\frac{{\rm tr}(B_i)}{n_i}=u_\vv,$$
since distinct assignments differ at two or more points and the letters are equidistributed. Jensen's inequality gives $\nu_\vv(U)^2=Q\<e^{2B}\xi,\xi\>\geq Qe^{2u_\vv}$. Applying the product formula to one non-zero maximal minor per point yields $\sum_\vv\beta_\vv u_\vv\geq 0$, whence
$$h_\infty(U)\geq\tfrac12\log Q-\sum_{\vv\nmid\infty}\beta_\vv u_\vv.$$
Extending $D$ by zero in the complementary coordinates gives $h_F(T)=\tfrac12\log Q$. Finally, taking $U$ to realize $h_R(T)$ and summing the local bounds proves the assertion, since $u_\vv\leq 0$ at the finite places and $P(U)=P(T)$.
\end{proof}

\section{The use of adelic comparison in the applications}\label{sect:applications}

\noindent The applications in \cite{ERH} and \cite{BSD} differ in the order of the quantifiers in adelic comparison.

\subsection{The extended Riemann hypothesis}\label{sect:erh}
In \cite{ERH}, Sect.\ 4.3, the geometric tensor functional $H$ is fixed before the choice of the number field, the tensor and the scale. The admissible local functionals are required to be bounded above by $H+\lambda\log\nu_\vv$ on {\it every} non-zero tensor. Rescaling identifies their set bijectively with $\cX_\vv$. Joint convexity follows from the other rules, cf.\ \cite{ERH}, Sect.\ 4. Thus, by Prop.\ \ref{prop:support}, the supremum occurring there is
$$B_{\vv,\lambda}(T;\xx)=\max_{P\in\cX_\vv}P_\lambda(T;\xx)
=\lambda q_\vv(T;\xx/\lambda).$$
For integral $T\neq 0$, \eqref{eq:global} bounds the sum of the non-negative weighted losses by $\lambda h_R(T)$. Here one may choose the maximizing functional separately for each $T$. An upper bound for the maximum must hold for every admissible functional. The applications to the Riemann hypothesis and to Hecke characters of finite order are discussed in \cite{ERH}, Sect.\ 1.

\subsection{The rank conjecture of Birch and Swinnerton-Dyer}\label{sect:bsd}
In the proof of Prop.\ 3.43 and in Thm.\ 3.82 of \cite{BSD} one needs fixed averages, common to {\it all} tensors in the comparison, for a given number field, prescribed embeddings and scales $1/t$, $t\in\Z_{\geq 1}$. On this field we may take
$$A_{\vv,t}(T;\xx):=\frac1t\int_{\cX_\vv} P(T;t\xx)\,d\mu_{F,\vv}(P).$$
The given embedding at $\vv$ identifies $F$ isometrically with its image. Products and direct sums are evaluated at the same $P$ before taking the average. Additivity on products passes to the average, whereas the non-linear direct sum rule is used for each $P$ separately. For any $r$ continuous real-valued functions of $P$, the vector of their integrals lies in the convex hull of their compact joint range. By Carath\'eodory's theorem there are therefore common weights on at most $r+1$ functionals for this particular list. The measure of Sect.\ \ref{sect:laws} works for every list.

\subsection{The product formula}\label{sect:productformula}
Putting $L_\vv=B_{\vv,\lambda}$ in the first case and $L_\vv=A_{\vv,t}$ with $\lambda=1/t$ in the second, we obtain for every non-zero tensor over $F$
$$0\leq\lambda h_\infty(T)+\sum_{\vv\nmid\infty}\beta_\vv\big(L_\vv(T)-H(T)\big).$$
Indeed, clearing denominators, we may apply \eqref{eq:global}, resp.\ Thm.\ \ref{thm:sim}, and cancel the scalar by the product formula. This proves absolute convergence as well. For integral $T$ the smaller height $h_R(T)$ suffices.

\begin{rem}
It is in this precise sense that the above two applications of adelic comparison admit an automorphic formulation. Given $H$, the positions, the operations of Sect.\ \ref{sect:obstructions} and \eqref{eq:criterion}, the comparison can be carried out on isomorphism classes of automorphic representations. It requires neither an intrinsic characterization of the image of $\Psi$ on morphisms, nor a tensor product on all intertwining operators, nor the descent of the individual archimedean functionals. Our argument uses the arithmetic inequalities and the indicated operations as inputs. It does not derive them from the automorphic spectrum. Our assertion concerns the comparison steps in \cite{ERH} and \cite{BSD}. It gives no independent proof of the extended or generalized Riemann hypothesis or of the Birch and Swinnerton-Dyer conjecture.
\end{rem}

\section{Integral tensors as Euler classes of Fourier characters}\label{sect:euler}

\noindent The determinants of the two matrices in the introduction are $1$ and $p^m$. For $b\geq 1$ the first is a unit modulo $p^b$, while the second vanishes modulo $p^b$ precisely for $b\leq m$. We interpret this congruence as the vanishing of the integral Euler class of a character line. Following \cite{EC}, we relate the corresponding congruence depths for tensor powers to the local maximum of Sect.\ \ref{sect:erh}. The classifying spaces used here are those of compact abelian groups. We make no assertion about the cohomology of a locally symmetric space attached to $G$.

\subsection{The character of an integral tensor}\label{sect:eulerchar}
Let $L=L_1\otimes_R\cdots\otimes_R L_k$ be the module of tensors of a given format, $N=\rk_R L$ and $d=[F:\Q]$. For a finitely generated abelian group $M$ put $\mathbb T_M=\Hom_\Z(M,\R/\Z)$, with its compact topology. For $X\in M$ the character $\chi_X(z)=\exp(2\pi i z(X))$ defines a complex line bundle $\mathcal L_X=E\mathbb T_M\times_{\mathbb T_M}\C_{\chi_X}$ over $B\mathbb T_M$. We fix the associated bundle convention and give the underlying real plane its complex orientation. Thus, cf.\ \cite{hatcher}, Prop.\ 3.13(c),
$$e_M(X):=e\big((\mathcal L_X)_\R\big)=c_1(\mathcal L_X)\in H^2(B\mathbb T_M,\Z).$$
For $b\geq 0$ denote by $\Gamma_{\vv,b}=\mathbb T_{L/\p_\vv^bL}\subseteq\mathbb T_L$ the subgroup obtained by dualizing reduction and by $e_{\vv,b}(X)$ the restriction of $e_L(X)$ to $B\Gamma_{\vv,b}$. In particular, $\Gamma_{\vv,0}$ is trivial.

\begin{prop}\label{prop:euler}
The following square of $R$-modules commutes and its vertical arrows are isomorphisms.
$$\begin{array}{ccc}
L & \longrightarrow & L/\p_\vv^b L\\[2pt]
\big\downarrow{\scriptstyle e_L} && \big\downarrow{\scriptstyle e_{L/\p_\vv^b L}}\\[2pt]
H^2(B\mathbb T_L,\Z)&\stackrel{\res}{\longrightarrow}&H^2(B\Gamma_{\vv,b},\Z)
\end{array}$$
\end{prop}
\begin{proof}
Here $a\in R$ acts on cohomology by pullback under the dual of multiplication by $a$. Choosing a $\Z$-basis of $L$, we obtain $B\mathbb T_L\simeq(\C P^\infty)^{dN}$. The coordinate characters give the generators in degree two and tensoring character lines adds their first Chern classes. For a finite abelian group $\Gamma$, averaging gives $H^j(B\Gamma,\R)=0$ for $j>0$. Hence the connecting map for $0\ra\Z\ra\R\ra\R/\Z\ra 0$ identifies $\Hom(\Gamma,\R/\Z)$ with $H^2(B\Gamma,\Z)$. It takes a character to the first Chern class of its line, up to the fixed sign convention, cf.\ \cite{atiyah}, Prop.\ 1.3 and the discussion following it. Apply this to $\Gamma_{\vv,b}$ and use finite biduality. For any homomorphism $f:M\ra M'$ we have $\chi_{fX}=\chi_X\circ\widehat f$, where $\widehat f$ denotes precomposition with $f$. Consequently,
$$e_{M'}(fX)=(B\widehat f)^*e_M(X),$$
which proves both commutativity and $R$-linearity.
\end{proof}

\noindent In particular,
$$e_{\vv,b}(X)=e_{\vv,b}(Y)\quad\Longleftrightarrow\quad X\equiv Y\bmod\p_\vv^b L.$$
Either condition is equivalent to the existence of a nowhere vanishing section of the character line of $X-Y$ on $B\Gamma_{\vv,b}$. Indeed, such a section trivializes the line and conversely vanishing of the Euler class makes the character trivial. Restriction from $b+1$ to $b$ is reduction, whence the inverse limit of the groups in the lower right hand corner is $L\otimes_R\O_\vv$. It is essential here to use integral coefficients.

\medskip
\noindent Retaining the individual factors gives a categorical interpretation. Consider tuples of compact tori $S_i$ whose character lattices $X^*(S_i)$ are endowed with finite free $R$-module structures, together with a class in $H^2(B\mathbb T_M,\Z)$ for $M=X^*(S_1)\otimes_R\cdots\otimes_R X^*(S_k)$. A morphism to $(S'_i,e')$ consists of continuous homomorphisms $S'_i\ra S_i$ inducing $R$-linear maps $f_i$ on characters, such that $e'=(B\widehat{\bigotimes_i f_i})^*e$. The assignment
$$T\longmapsto\big((\mathbb T_{L_i})_{i\in I},e_L(T)\big)$$
is an equivalence with this category. Indeed, taking character lattices and applying $e_M^{-1}$ gives a quasi-inverse by biduality for tori and Prop.\ \ref{prop:euler}. We have retained the individual $R$-module structures and the tuple of maps. Even $\bigotimes_i f_i$ alone need not determine the $f_i$. The equivalence is therefore compatible with Prop.\ \ref{prop:full}. The product of tensors uses the tensor product of the character lattices and changes the classifying space, keeping degree two. A cup product of two such classes would have degree four. For a direct sum on $S$, the class is the sum of the pullbacks under the duals of the specified block inclusions.

\subsection{Fourier coefficients and principal congruence subgroups}\label{sect:eulerfourier}
Choose bases, so that $L=R^N$, and let $\psi=\prod_\vv\psi_\vv$ be the standard trace character of $F\backslash\A$. Write $\mathfrak d_\vv$ for the local different. With columns for tensors and rows for the variables of integration put
$$J_{\vv,b}:=\varpi_\vv^{-b}\mathfrak d_\vv^{-1}\O_\vv^{1\times N},\qquad
 n(x):=\begin{pmatrix}1&x\\0&I_N\end{pmatrix}.$$
The annihilator of $J_{\vv,b}$ under $\psi_\vv(zX)$ is $\varpi_\vv^b\O_\vv^N$. By adelic duality the characters of $(F\backslash\A)^N$ trivial on $\prod_{\vv\nmid\infty}J_{\vv,0}$ are therefore precisely the $\psi(xX)$ with $X\in L$. Thus the quotient by this product is $\mathbb T_L$, and $J_{\vv,b}/J_{\vv,0}$ maps isomorphically onto $\Gamma_{\vv,b}$ by the local pairing. For an automorphic form $\Phi$ on $\GL_{N+1}(\A)$ put
$$W_X(\Phi):=\int_{(F\backslash\A)^N}\Phi(n(x))\overline{\psi(xX)}\,dx,\qquad
(Q_Y\Phi)(g):=\int_{J_{\vv,b}}\Phi(gn(z))\overline{\psi_\vv(zY)}\,dz,$$
with probability Haar measures, inserting $z$ at $\vv$ only. Thus $Q_Y$ is the character projector of \cite{grobner-book}, (2.33), for the compact group $n(J_{\vv,b})$ and its character $n(z)\mapsto\psi_\vv(zY)$, cf.\ also Sect.\ \ref{sect:types}. Right translation by $n(z)$ multiplies $W_X$ by $\psi_\vv(zX)$. Hence for $X,Y\in L$ character orthogonality gives
$$W_X(Q_Y\Phi)=\triv_{\{e_{\vv,b}(X-Y)=0\}}\,W_X(\Phi).$$
In particular, for $\alpha=(\vv,b,Z)$, $\vv\mid p$, $b\geq 1$, $A=R/\p_\vv^b$, we obtain the following identity linking the two automorphic constructions,
\begin{equation}\label{eq:eulerfourier}
 W_X\left(\sum_{\bar Y\in L/\p_\vv^b L}\#\Hom_A(Z,\bar Y)\,Q_Y\Phi\right)
 =\Delta_{p,c_\alpha}(\Psi(X))\,W_X(\Phi).
\end{equation}
Indeed, for any choice of lifts $Y$ only the term $\bar Y=\bar X$ can contribute, and its coefficient is given by \eqref{eq:levels}. No non-vanishing assumption on $W_X(\Phi)$ is needed. The chosen Fourier index specifies a class, whereas \eqref{eq:levels} determines its orbit under the changes of bases of the factors. In \eqref{eq:eulerfourier} the group on the left varies with the format, while the integer $n\geq 3$ on the right remains fixed.

\subsection{Congruence depth of Euler classes on tensor powers}\label{sect:eulerdepth}
Fix $H$ as in Sect.\ \ref{sect:geometry}, the positions $\xx$ and a non-zero integral tensor $T$. By Prop.\ \ref{prop:euler} and Sect.\ \ref{sect:local} the number $g_b(T)$ of \eqref{eq:lifts} is the infimum of $H(Y)$ over all $Y\in L$ such that $e_{\vv,b}(Y)=e_{\vv,b}(T)$. For $\delta>0$ we measure the depth to which the Euler class of $T^m$ can be preserved by a tensor of geometric value strictly below $m(H(T)-\delta)$. We put
$$b_{\vv,m}(\delta):=\sup\{b\in\Z_{\geq 0}\mid\exists\,Y\in L^{\otimes_R m},\
 e_{\vv,b}(Y)=e_{\vv,b}(T^m),\ H(Y)<m(H(T)-\delta)\}.$$
Here we group the factors of the power at each point and take the classifying space for this new format. The choice $Y=0$ always gives level zero. The strict inequality avoids assuming that an infimum is attained.

\begin{prop}\label{prop:depth}
With the notation of Sects.\ \ref{sect:input} and \ref{sect:local} we have
\begin{align*}
\rho_\vv(T)&:=\lim_{\delta\downarrow 0}\liminf_{m\ra\infty}\frac{b_{\vv,m}(\delta)}{m}
=\lim_{\delta\downarrow 0}\limsup_{m\ra\infty}\frac{b_{\vv,m}(\delta)}{m},\\
\ell_\vv\rho_\vv(T)&=-c_\vv(T)
=\lim_{t\ra\infty}\big(tH(T;\xx)-p_\vv(T;t\xx)\big).
\end{align*}
These identities hold in $[0,\infty]$ without assuming \eqref{eq:residual}.
\end{prop}
\begin{proof}
We give the argument of \cite{EC}, Thm.\ 5.1, in the notation of Lem.\ \ref{lem:local}. By homogeneity, replacing $\xx$ by $t\xx$ multiplies every finite $g_b$ by $t$. Hence $d_\vv(t,T):=tH(T)-p_\vv(T;t\xx)$ is the limit as $m\ra\infty$ of
$$D_m(t):=\min_{b\geq 1}\left\{t\left(H(T)-\frac{g_b(T^m)}m\right)+\frac{(b-1)\ell_\vv}m\right\}.$$
A zero residue contributes $+\infty$. The minimum exists since $T^m$ itself is a lift, its reduction is eventually non-zero and the last summand tends to infinity. In particular $d_\vv(t,T)$ is non-negative and non-decreasing in $t$.

\medskip
\noindent Write $k=b_{\vv,m}(\delta)$. The admissible levels form an initial interval. Up to level $k$ the first summand is at least $t\delta$, and above $k$ the last summand is at least $k\ell_\vv/m$. Testing $b=k+1$ when $k$ is finite gives
$$\min(t\delta,k\ell_\vv/m)\leq D_m(t)\leq t\delta+k\ell_\vv/m.$$
If $R_\delta^+$ and $R_\delta^-$ denote the upper and lower limits, respectively, of $k\ell_\vv/m$, it follows that
$$\min(t\delta,R_\delta^+)\leq d_\vv(t,T)\leq t\delta+R_\delta^-.$$
Let $t\ra\infty$ in the left hand inequality and $\delta\downarrow 0$ at fixed $t$ in the right hand inequality. We obtain
$$\lim_{\delta\downarrow 0}R_\delta^+\leq\sup_{t>0}d_\vv(t,T)\leq\lim_{\delta\downarrow 0}R_\delta^-,$$
which proves equality throughout. In particular, we have not interchanged the two limits.

\medskip
\noindent Finally let $s_m(\delta)$ be the infimum of $\log\nu_\vv(T^m-Z)$ over the $Z$ in the definition of $c_\vv(T)$ with $\eta=\delta$. Since $Z=0$ is allowed, it suffices to use $\vv$-integral $Z$. At each given depth we may clear denominators as in Sect.\ \ref{sect:local}. Comparing the weak inequality for $Z$ with the strict one for $Y$ gives
$$-\ell_\vv b_{\vv,m}(\delta/2)\leq s_m(\delta)\leq-\ell_\vv b_{\vv,m}(\delta).$$
Dividing by $m$, taking the lower limit and then letting $\delta\downarrow 0$ proves the assertion concerning $c_\vv$.
\end{proof}

\subsection{The comparison criterion in terms of Euler classes}\label{sect:eulercriterion}
Recall that $\cD$ denotes the products of binary labels on arbitrary non-empty finite sets of points, including the empty product. To account for precisely the auxiliary tensors in \eqref{eq:criterion} put
$$\rho_\vv^*(T):=\sup_{D\in\cD}\rho_\vv(TD).$$
Integral changes of bases of the factors modulo $\p_\vv^b$ induce changes of bases of the grouped powers at the same level. Lifting them to the localization $R_{\p_\vv}$ preserves $H$ in both directions. Thus the reduction orbits in Sect.\ \ref{sect:inversion} suffice for these calculations once $H$ and the positions are given.

\begin{thm}\label{thm:eulercriterion}
For a fixed geometric tensor functional $H$ the existence of the simultaneous measures of Thm.\ \ref{thm:sim} is equivalent to the inequality
\begin{equation}\label{eq:eulercriterion}
 \frac1{[F:\Q]}\sum_{\vv\nmid\infty}\rho_\vv^*(T)\log {\rm N}\p_\vv
 \ \leq\ h_R([\Psi(T)])
\end{equation}
for every $F$, every non-zero integral tensor $T$ and every placement. Under these equivalent conditions the local maximum of Sect.\ \ref{sect:erh} satisfies
\begin{equation}\label{eq:eulermax}
\lim_{\lambda\downarrow 0}\frac{H(T;\xx)-B_{\vv,\lambda}(T;\xx)}{\lambda}
=\ell_\vv\rho_\vv^*(T).
\end{equation}
\end{thm}
\begin{proof}
By Sect.\ \ref{sect:criterion} it suffices to compare \eqref{eq:criterion} and \eqref{eq:eulercriterion}. We follow \cite{EC}, Sect.\ 6 and Prop.\ 8.1. Apply \eqref{eq:criterion} to the positions of $TD$ dilated by $t$ and let $t\ra\infty$. Prop.\ \ref{prop:depth} gives the required bound on every finite sum with $\rho_\vv(TD)$ in place of $\rho_\vv^*(T)$, since $\beta_\vv\ell_\vv=\log {\rm N}\p_\vv/[F:\Q]$. Now $d_\vv(t,XD')\geq d_\vv(t,X)$ for every $D'\in\cD$, by subadditivity of $p_\vv$ and $p_\vv(D';t\xx)\leq tH(D')$. Multiplying finitely many choices of $D$ therefore permits taking the supremum separately at each place of a finite set. Taking the supremum over finite sets gives \eqref{eq:eulercriterion}. Conversely $d_\vv(1,TD)\leq\ell_\vv\rho_\vv^*(T)$, proving \eqref{eq:criterion}.

\medskip
\noindent Finally, putting $t=1/\lambda$, Prop.\ \ref{prop:support} and the definition of $q_\vv$ give
$$\frac{H(T;\xx)-B_{\vv,\lambda}(T;\xx)}{\lambda}
=tH(T;\xx)-q_\vv(T;t\xx)=\sup_{D\in\cD}d_\vv(t,TD),$$
since dilation permutes the allowed placements of the labels. By monotonicity in $t$ the limit on the right is the supremum over $t$ and $D$ in either order. The assertion follows from Prop.\ \ref{prop:depth}.
\end{proof}

\subsection{Two examples}\label{sect:eulerexamples}
Assume the equivalent conditions of Thm.\ \ref{thm:eulercriterion}. In both examples we compute \eqref{eq:eulermax} directly. In fact, for every $P\in\cX_\vv$ and every $\lambda>0$ we have
$$P_\lambda(T;\xx)\leq\lambda p_\vv(T;\xx/\lambda)\leq H(T;\xx).$$
If the ordinary sum estimate of Lem.\ \ref{lem:local} gives the value on the left as an upper bound for the middle term, then $\rho_\vv(T)=\rho_\vv^*(T)$ by Prop.\ \ref{prop:depth} and \eqref{eq:eulermax}.

\begin{ex}\label{ex:eulermatrix}
Let $T$ be a matrix of rank $r>0$ at two points of distance $w>0$ and let $h_1\leq\ldots\leq h_r$ be the valuations of its non-zero Smith factors at $\vv$. The entries of $\bigwedge^j T$ are the minors of order $j$. Taking the Euler class in the corresponding lattice, we obtain by Prop.\ \ref{prop:euler} and Smith reduction
$$\max\{b\geq 0\mid e_{\vv,b}(\textstyle\bigwedge^j T)=0\}=\sum_{i=1}^j h_i,\qquad 1\leq j\leq r.$$
In Smith form over $R_{\p_\vv}$ the diagonal entries form disjoint blocks. The direct sum rule for $P_\lambda$ and the ordinary sum estimate for $p_\vv$ applied to these same entries give
$$H(T)=w\log r,\qquad P_\lambda(T)=\lambda p_\vv(T;\xx/\lambda)
=w\log\sum_{i=1}^r\exp(-\lambda\ell_\vv h_i/w).$$
Differentiating at zero gives $\rho_\vv(T)=\rho_\vv^*(T)=\frac1r\sum_i h_i$. Thus the matrices $I_2$ and $\operatorname{diag}(1,p^m)$ of the introduction have rates $0$ and $m/2$ at $p$, respectively.
\end{ex}

\begin{ex}\label{ex:eulertriangle}
The rate need not even be rational. Following \cite{EC}, Ex.\ 9.2, cf.\ also \cite{bronder}, Prop.\ 3.4, place $\Z^3,\Z^3,\Z^2$ at the vertices of a unit equilateral triangle and put
$$T=(e_1\otimes e_1+e_2\otimes e_2)\otimes f_1+2e_3\otimes e_3\otimes f_2.$$
The two summands occupy disjoint blocks at all three points. The third factor in the first block has dimension one. Hence the first block has value $\log 2$ for both $H$ and $P_\lambda$. The second block is pure with scalar $2$. Applying the two sum rules as above, with $w=3/2$ and $a=2^{1/w}=2^{2/3}$, yields
$$H(T)=w\log(a+1),\qquad P_\lambda(T)=\lambda p_p(T;\xx/\lambda)=w\log(a+\nu_p(2)^{\lambda/w}).$$
Consequently $\rho_2(T)=\rho_2^*(T)=1/(1+2^{2/3})$, whereas $\rho_p(T)=\rho_p^*(T)=0$ for $p\neq 2$. The irrational number thus arises as a limit of normalized integral congruence depths.
\end{ex}

\begin{rem}
One should distinguish the above Euler classes from the arithmetic first Chern class of the saturated line $\cM_T=(F\cdot T)\cap L$ over $\operatorname{Spec} R$, with the Euclidean metrics induced by the chosen bases at infinity, cf.\ Prop.\ \ref{prop:arch}. Let $a_\vv=\max\{b\geq 0\mid e_{\vv,b}(T)=0\}$. Since $\varpi_\vv^{-a_\vv}T$ generates this line locally, its normalized arithmetic degree, evaluated on the section $T$, is
$$\widehat{\deg}_n(\overline{\cM}_T)=\frac1d\sum_{\vv\nmid\infty}a_\vv\log{\rm N}\p_\vv-h_\infty(T).$$
The zero lift gives $\rho_\vv^*(T)\geq\rho_\vv(T)\geq a_\vv$. Requiring \eqref{eq:eulercriterion} for all tensors is therefore equivalent, by minimizing over the integral orbit, to requiring
$$\frac1d\sum_{\vv\nmid\infty}(\rho_\vv^*(T)-a_\vv)\log{\rm N}\p_\vv\leq-\widehat{\deg}_n(\overline{\cM}_T)$$
for all representatives. In Ex.\ \ref{ex:eulertriangle} every $a_p$ vanishes, although the correction at $2$ is strictly positive.

\medskip
\noindent The metrized line alone does not determine the correction. Indeed, take $T_\pm=\big(\begin{smallmatrix}2&1\\ \pm1&1\end{smallmatrix}\big)$ over $\Z$ at two distinct points, cf.\ \cite{EC}, Sect.\ 7. Both matrices are primitive of norm $\sqrt 7$. Hence $T_+\mapsto T_-$ identifies their metrized lines. The determinants are $1$ and $3$, so Ex.\ \ref{ex:eulermatrix} gives $\rho_3^*(T_+)=0$ and $\rho_3^*(T_-)=1/2$.
\end{rem}

\noindent Thus the Euler classes describe the congruences and, given $H$, the first-order loss of the local {\it maximum}. The height bound \eqref{eq:eulercriterion} still requires arithmetic input. To obtain common measures as in Sect.\ \ref{sect:bsd} one needs the additional argument of Sect.\ \ref{sect:laws}.

\subsection{Euler classes and Euler systems}\label{sect:eulersystems}
\noindent In connection with the rank conjecture of Birch and Swinnerton-Dyer, cf.\ Sect.\ \ref{sect:bsd}, we describe the coefficients of a Galois cocycle in terms of Euler classes and apply the functor $\Psi$ to the matrix of an integral Euler factor. Throughout this subsection $F=\Q$, so that $\A$ is the ring of adeles of $\Q$.

\begin{rem}[The coefficients]
Let $E/\Q$ be an elliptic curve, $p$ an odd prime and $M_b=E[p^b](\Qb)$. Put $\Gamma_b=\mathbb T_{M_b}$. By the naturality of the isomorphism in Prop.\ \ref{prop:euler} we obtain
$$T_pE\ \ira\ \varprojlim_b H^2(B\Gamma_b,\Z),\qquad
(X_b)_b\longmapsto(e_{M_b}(X_b))_b$$
as topological Galois modules. Indeed, $g$ acts on the right by $(B\widehat g)^*$, where $\widehat g$ denotes precomposition with $g$ on $M_b$, and the transition maps are induced by $[p]:M_{b+1}\ra M_b$. For instance, if $P\in E(K)$ for a number field $K\subset\Qb$, choose $Q_0=P$ and $pQ_{b+1}=Q_b$ in $E(\Qb)$. The Kummer class of $P$ is then represented by
$$g\longmapsto\big(e_{M_b}(gQ_b-Q_b)\big)_b,\qquad g\in{\rm Gal}(\Qb/K).$$
The Euler classes are the {\it values} of the cocycle. The curve supplies the Galois action. An element $u$ of the inverse limit alone gives only the coboundary $g\mapsto gu-u$.
\end{rem}

\begin{rem}[The norm relation]
Put $K_m=\Q(\mu_m)$ and $\Delta_m={\rm Gal}(K_m/\Q)$. For an odd prime $\ell\nmid mp$ of good reduction write $\sigma_\ell\in\Delta_m$ for arithmetic Frobenius. The cyclotomic norm relation has the form
$${\rm Cor}_{K_{m\ell}/K_m}(z_{m\ell})=\mathcal E_{\ell,m}z_m,\qquad
 z_m\in H^1(K_m,T_pE),$$
where $\mathcal E_{\ell,m}$ is a local Euler polynomial evaluated at a Frobenius element, cf.\ \cite{LZloc}, Def.~2.2. The index $m$ varies the field, whereas $b$ above varies the precision of the coefficients.

\medskip
\noindent For the matrix calculation we use the integral factor $P_\ell(\sigma_\ell^{-1})$, where
$$P_\ell(X)=\det(1-X{\rm Fr}_\ell\mid T_pE)=1-a_\ell X+\ell X^2,\qquad
a_\ell=\ell+1-\#E(\mathbb F_\ell)$$
and ${\rm Fr}_\ell$ is arithmetic Frobenius. The normalization matters here. Using ${\rm Fr}_\ell^{-1}$ in the determinant gives $\ell^{-1}X^2P_\ell(X^{-1})$. At $X=\sigma_\ell$ the multiplier $\ell^{-1}\sigma_\ell^2$ is a unit in $\Z_p[\Delta_m]$, but does not belong to $\Z[\Delta_m]$.

\medskip
\noindent Let $S$ be the permutation matrix of $\sigma_\ell$ on $\Z[\Delta_m]$, $D=P_\ell(S^{-1})$, $d=|\Delta_m|$ and $f={\rm ord}(\sigma_\ell)$. Write $P_\ell(X)=(1-\alpha X)(1-\beta X)$. Since $S$ consists of $d/f$ cycles of length $f$, the Frobenius point count gives
$$\det D=\big((1-\alpha^f)(1-\beta^f)\big)^{d/f}
=\big(\#E(\mathbb F_{\ell^f})\big)^{d/f}.$$
Place the two factors of $D$ at distinct points. Under the hypotheses of Ex.\ \ref{ex:eulermatrix} we obtain for every prime $q$
$$\rho_q^*(D)=\frac1d\max\{b\geq0\mid e_{q,b}(\textstyle\bigwedge^d D)=0\}
=\frac1f v_q\big(\#E(\mathbb F_{\ell^f})\big).$$
By Sect.\ \ref{sect:levels} the dimensions of the principal congruence invariants of $\Psi(D)$ determine the right hand side of
$$\frac1d\log\prod_{w\mid\ell} L_w(E/K_m,1)^{-1}
=\sum_{q\ {\rm prime}}\rho_q^*(D)\log q-\log\ell.$$
Indeed, each of the $d/f$ places $w$ contributes $\#E(\mathbb F_{\ell^f})/\ell^f$ to the product. No product over $\ell$ is taken.
\end{rem}

\medskip
\noindent The two automorphic representations play different roles. The weight two newform of $E$ supplies the Hecke eigenvalue $a_\ell$. The representation $\Psi(D)$ of $\GL_n(\A)$ records the integral orbit of the resulting matrix. For instance, replacing $S$ by $S^{-1}$ leaves this orbit unchanged, by conjugation with inversion on $\Delta_m$.

\medskip
\noindent Neither the classes $z_m$ nor a reciprocity law are furnished by this orbit. In the Rankin--Selberg setting, Kings, Loeffler and Zerbes \cite{KLZrec} relate their classes to special $L$-values and deduce bounds on Selmer groups. In Sect.\ \ref{sect:bsd} the passage from congruences to the averages used in adelic comparison requires the height bound \eqref{eq:eulercriterion} and the argument of Sect.\ \ref{sect:laws}.

\end{document}